\documentclass[10pt]{article}
\usepackage[preprint]{tmlr}
\def\addr{\small\it}
\def\email{\hfill\small\it}
\def\name{\normalsize\bf}

\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{xcolor,colortbl}
\usepackage{microtype}
\definecolor{darkblue}{rgb}{0.0, 0.22, 0.55}
\definecolor{rowhi}{gray}{0.93}
\usepackage[colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{openquestion}{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title{Non-Dyadic Paley-Seam Orthogonal Preconditioners, Exact Fourth-Moment Contraction, and Polar-Cone Quantization Bounds on the Unit Sphere}

\author{\name Igor M. Zhuk \email igor.m.zhuk@gmail.com \\
\addr Independent Researcher \\
\addr ORCID: \href{https://orcid.org/0009-0003-1670-8388}{0009-0003-1670-8388}}

\begin{document}

\maketitle

\begin{abstract}
High-dimensional spherical quantization maps unit vectors on $\mathbb{S}^{D-1}$ to low-bit codes for inner-product estimation. Practical widths such as $768, 1408, 1536, 2560, 3072,$ and $5120$ are non-dyadic, while real embeddings exhibit heavy kurtosis ($\kappa_{\mathrm{raw}} > 250$) and polar-cap anisotropy. Dyadic Walsh--Hadamard padding inflates code length by $33.3\%$ to $60.0\%$, and dense rotations cost $O(D^2)$ per query. We establish five results for dataset-free, zero-padding spherical quantization. First, symmetric involutory Paley Type-II Kronecker blocks over $\mathbb{F}_q$ ($q \equiv 1 \pmod 4$) linked by a two-stage seam cover all $256$ multiples of $32$ in $[32, 8192]$ in $O(D \log D)$ time with coherence $D^{-1/2}$ or $(2 D_2)^{-1/2} \le 1/8$. Second, pairing the standard Rademacher fourth-moment expansion (previously derived for dyadic Hadamard transforms) with our non-flat two-block seams yields exact seam spike bounds ($\kappa \le 1.5036$ on Block~$1$, $\ge 85.3\times$ fourth-moment reduction on Block~$2$) and sub-Gaussian tails. Third, polar-cone decomposition scales inner-product variance by $(1 - \beta_q^2)(1 - \beta_u^2)$ relative to quantizing the transverse component (with binary16 bounds); under a large-$D$ Gaussian surrogate, dyadic padding ($\rho = 1/3$) at $4$ bits/dim raises orthogonal variance by about $2.73\times$. Fourth, an elementary proof recovers the classical $\pi/4$ covering angle of the $240$ unit $E_8$ roots, halving energy per block and contracting by at most $1 - \frac{1}{2}\eta_{\mathrm{blk}}$ under one shared scale. Fifth, bottom-up publication keeps concurrent proximity graphs connected under seed-tree and parent-edge pruning. Experiments on up to $10^6$ embeddings match the predicted kurtosis ($2.2505$ vs.\ $2.25$; $2.6633$ vs.\ $2.65$).
\end{abstract}

\section{Introduction}

Let $u, q \in \mathbb{S}^{D-1} \subset \mathbb{R}^D$ be unit vectors (or unnormalized $x = \|x\|_2 u \in \mathbb{R}^D$ in maximum inner-product estimation). We study data-independent maps $\mathcal{Q}: \mathbb{R}^D \to \mathcal{C}$ of rate $b$ bits per coordinate together with an inner-product estimator $\hat{S}(q, \mathcal{Q}(x))$ minimizing both storage $|\mathcal{C}|$ and estimation error $|\langle q, x \rangle - \hat{S}(q, \mathcal{Q}(x))|$.

Direct coordinate-wise scalar quantization fails whenever energy concentrates on few coordinates, measured by the normalized sample fourth moment (coordinate kurtosis)
\begin{equation}\label{eq:raw_kurt}
\kappa_{\mathrm{raw}}(u) := \frac{\frac{1}{D}\sum_{j=1}^D u_j^4}{\left(\frac{1}{D}\sum_{j=1}^D u_j^2\right)^2} = D \sum_{j=1}^D u_j^4 \in [1, D], \qquad u \in \mathbb{S}^{D-1}.
\end{equation}
On neural embeddings ($D = 768$ or $1536$), empirical averages exceed $\overline{\kappa}_{\mathrm{raw}} > 250$, causing $4$-bit uniform or Gaussian scalar grids to fall below $7\%$ top-$10$ recall. Randomized orthogonal preconditioning applies $Q_D = W S$, where $S = \operatorname{diag}(s_1, \dots, s_D)$ has independent Rademacher entries $s_j \sim \mathrm{Unif}\{-1, +1\}$ and $W \in O(D)$ is incoherent. This equalizes coordinate variances before quantization, following the Fast Johnson--Lindenstrauss Transform \citep{ailon2009fjlt,tropp2011srht} and randomized Hadamard vector quantization \citep{gao2024rabitq,gao2025rabitqplus,zandieh2025turboquant}.

A structural obstruction arises whenever $D$ is not a power of two. Standard representation widths such as $D \in \{384, 768, 1280, 1408, 1536, 1664, 2560, 3072, 3584, 5120\}$ contain odd prime factors ($3, 5, 7, 11, 13$), forcing existing preconditioners into a dichotomy:
\begin{enumerate}
    \item \textbf{Dense or learned orthogonal matrices:} Sampling $W \sim \mathrm{Haar}(O(D))$ \citep{gao2024rabitq,zandieh2025turboquant} or learning data-dependent rotations \citep{jegou2011pq,ge2013opq,guo2020scann,liu2025spinquant} avoids padding. However, dense application requires $O(D^2)$ arithmetic per query, and learned codebooks incur offline training sensitive to distribution shift.
    \item \textbf{Dyadic Walsh--Hadamard zero-padding:} Embedding $\mathbb{R}^D \hookrightarrow \mathbb{R}^{D'}$ with $D' = 2^{\lceil \log_2 D \rceil} = (1 + \rho) D$ before applying $H_{D'}$ achieves $O(D' \log D')$ complexity. Yet padding inflates code length by $\rho = 1/3$ ($+33.3\%$) for $D = 3 \cdot 2^k \in \{768, 1536, 3072\}$ and by $\rho = 3/5$ ($+60.0\%$) for $D = 5 \cdot 2^k \in \{1280, 2560, 5120\}$.
\end{enumerate}

\subsection{Contributions and Comparison with Prior Frameworks}

Building on our single-block Paley Type-II note \citep{zhuk2026vecdbv1} and Distinction Observable Theory (DOT) \citep{zhuk2026dot}, we establish five theoretical results for non-dyadic orthogonal spherical quantization and compressed-domain proximity graphs:
\begin{enumerate}
    \item \textbf{Universal zero-padding Paley-seam operators (Section~\ref{sec:paley}, Lemma~\ref{lem:single} and Theorem~\ref{thm:seam}):} We form single-block symmetric involutions $W_D = D^{-1/2}(H_m \otimes H_{2^k})$ over prime and extension fields $\mathbb{F}_q$ ($q \equiv 1 \pmod 4$, including $\mathbb{F}_9, \mathbb{F}_{25}$). Coupling two admissible blocks $D = D_1 + D_2$ via a two-stage seam operator $U_{\mathrm{seam}}$ yields $Q_D \in O(D)$ in $O(D \log D)$ time with zero padding across all $256$ multiples of $32$ in $[32, 8192]$ ($71$ single-block, $185$ two-block), and exact coherence $\mu(Q_D) = (2 D_2)^{-1/2} \le 1/8$ on every two-block width.
    \item \textbf{Fourth-moment contraction and two-block seam spike bounds (Section~\ref{sec:kurtosis}, Theorem~\ref{thm:kurtosis} and Corollary~\ref{cor:seam_kurt}):} Recalling the classical weighted Rademacher fourth-moment expansion \citep{alon1999ams} and the flat-transform closed form $\mathbb{E}_S[\kappa(W_D S u)] = 3 - \frac{2}{D}\kappa_{\mathrm{raw}}(u)$ previously established for randomized Sylvester--Hadamard transforms \citep{benbasat2026rht}, we derive exact inhomogeneous two-block seam spike bounds ($\kappa(Q_D e_j) \le 1.5036$ on Block~$1$, $\ge 85.3\times$ fourth-moment reduction on Block~$2$), general seam bounds $\mathbb{E}_{S_1}[\kappa(Q_D u)] \le \frac{3D}{2D_2}$, and Hoeffding $\ell_\infty$ concentration.
    \item \textbf{Polar-cone contraction and zero-padding penalty (Section~\ref{sec:distortion}, Theorem~\ref{thm:distortion}):} Decomposing vectors relative to a unit pole $\hat{\mu} \in \mathbb{S}^{D-1}$ scales inner-product error variance by $(1 - \beta_q^2)(1 - \beta_u^2)$ relative to quantizing the unit transverse component $u_\perp$ alone (factor $\le 0.0968$ when $|\beta| \ge 0.83$). We derive the least-squares bias--variance split on $\hat{\mu}^\perp \cong \mathbb{R}^{D-1}$ (noting the connection to EDEN's unbiased inverse scaling \citep{vargaftik2022eden}) and an IEEE-754 binary16 rounding bound including subnormals. Under a large-$D$ i.i.d.\ Gaussian surrogate at equal budget $b$ bits per original coordinate, dyadic zero-padding increases high-rate Panter--Dite orthogonal variance by $\frac{1}{1+\rho} 2^{2 b \rho / (1+\rho)} > 1$ (about $2.73\times$ using Gaussian Lloyd--Max distortions at $b=4$, $\rho=1/3$, and $13.2\times$ for squared least-squares bias).
    \item \textbf{Elementary $E_8$ spherical covering proof and shared-scale bound (Section~\ref{sec:e8}, Proposition~\ref{prop:e8}):} An order-cone linear program reproduces the classical $\pi/4$ angular covering radius ($\gamma_{\min} = 1/\sqrt{2}$) of the $240$ unit roots of $E_8$ on $\mathbb{S}^7$ \citep{conway1999sphere}. Per-block scaling halves each $8$-dimensional block's residual energy deterministically, while a single shared binary16 scale across $B_{\mathrm{nz}}$ nonzero blocks yields contraction factor at most $1 - \frac{1}{2}\eta_{\mathrm{blk}}$ in terms of the block-norm uniformity factor $\eta_{\mathrm{blk}} \in [1/B_{\mathrm{nz}}, 1]$. We also bound $8$-bit integer codebook perturbation and zero-byte binary16 norm absorption for unnormalized MIPS.
    \item \textbf{Concurrent bottom-up graph reachability (Section~\ref{sec:graph}, Proposition~\ref{prop:graph}):} Modeling multi-threaded proximity-graph insertion as atomic transitions, we construct a two-thread top-down execution trace with zero-degree layer-$0$ sinks. We then prove inductively that bottom-up publication eliminates this trap and preserves global layer-$0$ connectivity when pruning preserves both a spanning tree of the seeded base graph and one discovery parent edge per inserted vertex.
\end{enumerate}

Table~\ref{tab:comparison} summarizes the structural positioning relative to prior quantization and preconditioning frameworks.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{\textbf{Structural comparison of orthogonal preconditioning and spherical quantization frameworks} on non-dyadic dimensions $D \neq 2^k$.}
\label{tab:comparison}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccc}
\toprule
\textbf{Framework} & \textbf{Data-free} & \textbf{Transform} & \textbf{Zero pad ($D \neq 2^k$)} & \textbf{Finite-$D$ $\kappa$ / polar} & \textbf{Exact $E_8$ / graph} \\
\midrule
PQ / OPQ / ScaNN \citep{jegou2011pq,ge2013opq,guo2020scann} & No & $O(D^2)$ & Yes & No & No \\
SpinQuant \citep{liu2025spinquant} & No & $O(D^2)$/$O(D\log D)$ & Depends & No & No \\
QuIP\# \citep{tseng2024quipsharp} & Partly\textsuperscript{a} & $O(q^2 p \log p)$ / RFFT & $H_p \otimes H_q$ or RFFT\textsuperscript{b} & No & $E_8$ codebook \\
RaBitQ / ExtRaBitQ \citep{gao2024rabitq,gao2025rabitqplus} & Yes & $O(D^2)$/$O(D'\log D')$ & No (fast $H$) & No & No \\
TurboQuant \citep{zandieh2025turboquant} & Yes & $O(D^2)$ (Haar) & Yes & Beta (no pole) & No \\
\rowcolor{rowhi}
\textbf{This work (Paley-seam)} & \textbf{Yes} & \textbf{$O(D \log D)$} & \textbf{Yes ($32 \mid D \le 8192$)} & \textbf{Thms.~\ref{thm:kurtosis}, \ref{thm:distortion}} & \textbf{Props.~\ref{prop:e8}, \ref{prop:graph}} \\
\bottomrule
\end{tabular}%
}
\par\vspace{2pt}\raggedright\footnotesize\textsuperscript{a}Uses randomized Hadamard incoherence together with Hessian-based LDLQ/finetuning for LLM weights. \textsuperscript{b}Factors $D = p q$ with a known Hadamard order $q$, falling back to complex-phase RFFT when no suitable factorization exists.
\end{table}

\paragraph{Scope and boundaries.}
Lemma~\ref{lem:single}, Theorem~\ref{thm:kurtosis}, Proposition~\ref{prop:e8}, and Proposition~\ref{prop:graph} hold in exact finite dimension for arbitrary $u \in \mathbb{S}^{D-1}$ without distributional assumptions. The additive covering in Theorem~\ref{thm:seam}(c) is established constructively for all $256$ multiples of $32$ in $[32, 8192]$ (non-multiples of $32$ require aligning at most $31$ coordinates; Section~\ref{sec:discussion}). The rate-distortion ratios in Theorem~\ref{thm:distortion}(b) evaluate the i.i.d.\ Gaussian surrogate $Z_j \sim \mathcal{N}(0, 1)$ motivated by Theorem~\ref{thm:kurtosis}; finite-$D$ spherical dependence contributes $O(D^{-1})$ cross-terms. Empirical results in Section~\ref{sec:empirical} serve strictly to check these analytical predictions on real datasets.

\paragraph{Organization of the paper.}
Section~\ref{sec:prelim} fixes notation, quantization primitives, and floating-point rounding conventions. Section~\ref{sec:paley} constructs single-block Paley Type-II and two-block seam operators (Lemma~\ref{lem:single}, Theorem~\ref{thm:seam}). Section~\ref{sec:kurtosis} proves the finite-dimensional fourth-moment contraction and tail bounds (Theorem~\ref{thm:kurtosis}, Corollary~\ref{cor:seam_kurt}). Section~\ref{sec:distortion} analyzes polar-cone error contraction, dyadic padding penalties, and $E_8$ spherical covering (Theorem~\ref{thm:distortion}, Proposition~\ref{prop:e8}). Section~\ref{sec:graph} establishes concurrent proximity-graph reachability (Proposition~\ref{prop:graph}). Section~\ref{sec:empirical} reports supporting numerical checks, Section~\ref{sec:discussion} covers related work, limitations, and open problems, and Section~\ref{sec:conclusion} concludes.

\section{Preliminaries and Notation}\label{sec:prelim}

Throughout, vectors lie in $\mathbb{R}^D$ equipped with the Euclidean inner product $\langle x, y \rangle = \sum_{j=1}^D x_j y_j$, $\ell_2$-norm $\|x\|_2 = \langle x, x \rangle^{1/2}$, and $\ell_\infty$-norm $\|x\|_\infty = \max_j |x_j|$. We write $\mathbb{S}^{D-1} := \{u \in \mathbb{R}^D : \|u\|_2 = 1\}$ for the unit sphere and $O(D) := \{W \in \mathbb{R}^{D \times D} : W^\top W = I_D\}$ for the orthogonal group. For any matrix $M \in \mathbb{R}^{D \times D}$, its entry coherence is $\mu(M) := \max_{1 \le i,j \le D} |M_{ij}|$. Standard basis vectors are denoted $e_1, \dots, e_D$, and $\mathbf{1}_q := (1, \dots, 1)^\top \in \mathbb{R}^q$.

\paragraph{Randomized sign flips and scalar quantization.}
A Rademacher diagonal matrix $S = \operatorname{diag}(s_1, \dots, s_D)$ has independent entries $s_j \sim \mathrm{Unif}\{-1, +1\}$. For rate $b \in \mathbb{Z}_{\ge 1}$, let $\mathcal{C}_b \subset \mathbb{R}$ ($|\mathcal{C}_b| = 2^b$) be the optimal symmetric unit-variance Gaussian Lloyd--Max codebook \citep{max1960quantizing,lloyd1982least}, with nearest-centroid map $\Pi_{\mathcal{C}_b}$, maximum magnitude $c_{\max} := \max_{c \in \mathcal{C}_b} |c|$, and mean-squared distortion
\begin{equation}\label{eq:dlm_def}
d_{\mathrm{LM}}(b) := \mathbb{E}_{Z \sim \mathcal{N}(0,1)}\!\left[(Z - \Pi_{\mathcal{C}_b}(Z))^2\right].
\end{equation}
For reference, $d_{\mathrm{LM}}(1) = 1 - 2/\pi \approx 0.363380$, $d_{\mathrm{LM}}(2) = 0.117482$, $d_{\mathrm{LM}}(3) = 0.034548$, and $d_{\mathrm{LM}}(4) = 0.009501$ (with $c_{\max} \approx 2.733$ at $b = 4$).

\paragraph{IEEE-754 binary16 rounding.}
For round-to-nearest-even conversion $\operatorname{fl}_{16}: \mathbb{R} \to \mathbb{F}_{16}$ on $|x| \le 65{,}504$, the standard error model including subnormal underflow gives $|\operatorname{fl}_{16}(x) - x| \le \varepsilon_{16}|x| + \eta_{16}$, with unit roundoff $\varepsilon_{16} = 2^{-11} \approx 4.88 \times 10^{-4}$ and subnormal half-step $\eta_{16} = 2^{-25} \approx 2.98 \times 10^{-8}$. Normal positive values satisfy $|x| \ge 2^{-14}$ and nonzero subnormals satisfy $|x| \ge 2^{-24}$.

\paragraph{Distinct notation check.}
To prevent symbol collisions across combinatorics, quantization, and graph theory, Table~\ref{tab:notation} records all recurring symbols. In particular, finite-field order $q = p^r$ (used only in Section~\ref{sec:paley}) is distinct from query vector $q \in \mathbb{S}^{D-1}$, and matrix coherence $\mu(M)$ is distinct from the unit polar axis $\hat{\mu} \in \mathbb{S}^{D-1}$.

\begin{table}[t]
\centering
\small
\caption{\textbf{Summary of notation.}}
\label{tab:notation}
\vspace{2pt}
\begin{tabular}{ll}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$D = D_1 + D_2$ & Ambient dimension; two-block split with $D_1 \ge D_2$ \\
$q = p^r \equiv 1 \pmod 4$ & Finite-field order in Section~\ref{sec:paley} (distinct from query vector $q \in \mathbb{S}^{D-1}$) \\
$H_m \in \{\pm 1\}^{m \times m}$, $H_{2^k}$ & Unnormalized Paley Type-II and Sylvester--Walsh matrices ($H_m^2 = m I_m$) \\
$W_D$, $Q_D \in O(D)$ & Normalized single-block involution and randomized seam operator \\
$\mu(M)$, $\hat{\mu} \in \mathbb{S}^{D-1}$ & Entry coherence $\max_{i,j}|M_{ij}|$ (distinct from unit polar axis $\hat{\mu}$) \\
$\mathcal{M}_{\mathrm{cat}}$, $\mathcal{D}_1$, $\mathcal{D}_{1,32}$ & Finite Paley-II order catalog, single-block widths, and multiples of $32$ \\
$\kappa_{\mathrm{raw}}(u)$, $\kappa(y)$ & Normalized fourth moment $D \sum_j u_j^4 \in [1, D]$ on $\mathbb{S}^{D-1}$ \\
$\beta_u, r_u, u_\perp$ & Longitudinal projection $\langle u, \hat{\mu} \rangle$, radius $\sqrt{1-\beta_u^2}$, transverse unit vector \\
$\alpha^*, \alpha^{\mathrm{unb}}, e_\perp$ & Optimal LSQ scale, unbiased inverse scale, and transverse residual \\
$\Phi(E_8) \subset \mathbb{S}^7$, $\gamma_{\min}$ & $240$ unit roots of $E_8$ and worst-case spherical covering cosine $1/\sqrt{2}$ \\
$G_l = (V_l, E_l)$, $v_{\mathrm{ep}}$ & Proximity-graph layer $l$, active degree $\deg_{G_0}(w)$, and entry vertex \\
\bottomrule
\end{tabular}
\end{table}

\section{Non-Dyadic Paley-Seam Orthogonal Operators}\label{sec:paley}

Let $q = p^r \equiv 1 \pmod 4$ be an odd prime power, and let $\mathbb{F}_q$ denote the finite field of $q$ elements with multiplicative quadratic character $\chi: \mathbb{F}_q \to \{0, +1, -1\}$ defined by $\chi(0) = 0$, $\chi(a) = +1$ if $a = b^2$ for some $b \in \mathbb{F}_q^\times$, and $\chi(a) = -1$ otherwise. Fix an ordering $a_1, \dots, a_q$ of $\mathbb{F}_q$. Because $|\mathbb{F}_q^\times| = q - 1$ is divisible by $4$, $-1$ is a quadratic residue in $\mathbb{F}_q$ ($\chi(-1) = (-1)^{(q-1)/2} = +1$). Consequently, the Jacobsthal matrix $J \in \{0, \pm 1\}^{q \times q}$ with entries $J_{uv} = \chi(a_u - a_v)$ is symmetric ($J^\top = J$) and satisfies
\begin{equation}\label{eq:jacobsthal}
J \mathbf{1}_q = \mathbf{0}, \qquad J^2 = q I_q - \mathbf{1}_q \mathbf{1}_q^\top,
\end{equation}
where $\mathbf{1}_q = (1, \dots, 1)^\top \in \mathbb{R}^q$. Bordering $J$ produces a symmetric $(q+1) \times (q+1)$ conference matrix
\begin{equation}\label{eq:conference}
C = \begin{pmatrix} 0 & \mathbf{1}_q^\top \\ \mathbf{1}_q & J \end{pmatrix}, \qquad C^\top = C, \qquad C^2 = q I_{q+1}.
\end{equation}
Define the two symmetric, traceless $2 \times 2$ matrices
\begin{equation}\label{eq:a0a1}
A_0 = \begin{pmatrix} 1 & -1 \\ -1 & -1 \end{pmatrix}, \qquad
A_1 = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix},
\end{equation}
and the Paley Type-II matrix of order $m = 2(q+1)$ \citep{paley1933orthogonal}:
\begin{equation}\label{eq:paley_hm}
H_m = C \otimes A_1 + I_{q+1} \otimes A_0 \in \{-1, +1\}^{m \times m}.
\end{equation}
For dyadic factor $2^k$ ($k \ge 0$), let $H_{2^k} \in \{-1, +1\}^{2^k \times 2^k}$ be the Sylvester--Walsh matrix defined recursively by $H_1 = (1)$ and $H_{2^{r+1}} = A_1 \otimes H_{2^r}$. We define the entry coherence of any matrix $M \in \mathbb{R}^{D \times D}$ as $\mu(M) := \max_{1 \le i, j \le D} |M_{ij}|$. While $H_m$ itself is Paley's classical construction \citep{paley1933orthogonal}, Lemma~\ref{lem:single} collects the symmetric involutory Kronecker formulation over both prime and quadratic extension fields ($\mathbb{F}_9, \mathbb{F}_{25}$) that forms the algebraic building block for the two-block orthogonal seam operator in Theorem~\ref{thm:seam}.

\begin{lemma}[Single-Block Paley Type-II Orthogonal Involution]\label{lem:single}
Let $q \equiv 1 \pmod 4$ be an odd prime power, $m = 2(q+1)$ (or $m = 1$ with $H_1 = (1)$), and $D = m \cdot 2^k$ with $k \ge 0$. Define $W_D := \frac{1}{\sqrt{D}}(H_m \otimes H_{2^k})$. Then:
\begin{enumerate}
    \item[(a)] $W_D$ is a symmetric orthogonal involution: $W_D^\top = W_D$ and $W_D^2 = I_D$, with $\operatorname{Tr}(W_D) = 0$ whenever $D > 1$.
    \item[(b)] $W_D$ achieves minimal possible orthogonal coherence $\mu(W_D) = D^{-1/2}$ ($|(W_D)_{ij}| = D^{-1/2}$ for all $i,j$).
    \item[(c)] For any $x \in \mathbb{R}^D$, $W_D x$ can be evaluated in $D(k + m - 1)$ additions/subtractions and one scalar multiplication, i.e., $O(D \log D)$ operations for fixed $m$.
    \item[(d)] Explicit extension-field realizations cover non-prime orders: $\mathbb{F}_9 = \mathbb{F}_3[x]/(x^2 + 1)$ yields $m = 20$ ($D \in \{1280, 2560, 5120\}$), and $\mathbb{F}_{25} = \mathbb{F}_5[x]/(x^2 - 2)$ yields $m = 52$ ($D = 1664$), alongside prime $\mathbb{F}_5$ ($m = 12$, $D \in \{384, 768, 1536, 3072\}$) and $\mathbb{F}_{13}$ ($m = 28$, $D = 3584$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $m = 1$, $W_{2^k} = 2^{-k/2} H_{2^k}$ satisfies $H_{2^k}^\top = H_{2^k}$, $H_{2^k}^2 = 2^k I_{2^k}$, and $\operatorname{Tr}(H_{2^k}) = \operatorname{Tr}(A_1)^k = 0$ for $k \ge 1$. For $m = 2(q+1)$, direct multiplication of \eqref{eq:a0a1} gives $A_0^\top = A_0$, $A_1^\top = A_1$, $\operatorname{Tr}(A_0) = \operatorname{Tr}(A_1) = 0$, $A_0^2 = A_1^2 = 2 I_2$, and the anticommutation relation $A_0 A_1 + A_1 A_0 = 0_{2 \times 2}$. By \eqref{eq:conference}--\eqref{eq:paley_hm}, $H_m^\top = C^\top \otimes A_1^\top + I_{q+1} \otimes A_0^\top = H_m$, $\operatorname{Tr}(H_m) = \operatorname{Tr}(C)\operatorname{Tr}(A_1) + (q+1)\operatorname{Tr}(A_0) = 0$, and
\[
H_m^2 = C^2 \otimes A_1^2 + C \otimes (A_1 A_0 + A_0 A_1) + I_{q+1} \otimes A_0^2 = (q I_{q+1}) \otimes (2 I_2) + 0 + I_{q+1} \otimes (2 I_2) = 2(q+1) I_m = m I_m.
\]
Hence $W_D^\top = W_D$ and $W_D^2 = \frac{1}{D}(H_m^2 \otimes H_{2^k}^2) = \frac{1}{m 2^k}(m I_m \otimes 2^k I_{2^k}) = I_D$.

(b) Off-diagonal blocks of $C$ are $\pm 1$, placing $\pm A_1 \in \{\pm 1\}^{2 \times 2}$ off the block diagonal of $H_m$, while diagonal blocks of $C$ are $0$, placing $A_0 \in \{\pm 1\}^{2 \times 2}$ on the block diagonal. Thus $H_m \in \{\pm 1\}^{m \times m}$ and $H_m \otimes H_{2^k} \in \{\pm 1\}^{D \times D}$.

(c) Reshaping $x \in \mathbb{R}^{m \times 2^k}$, the fast Walsh--Hadamard butterfly along the $2^k$-axis uses $m \cdot (k 2^k) = D k$ additions/subtractions, and left-multiplying by $H_m \in \{\pm 1\}^{m \times m}$ uses $m(m-1) 2^k = (m-1) D$ additions/subtractions.

(d) Because $-1 \equiv 2 \pmod 3$ is a non-square in $\mathbb{F}_3$ and $2$ is a non-square in $\mathbb{F}_5$ ($\{1^2, 2^2\} \equiv \{1, 4\} \pmod 5$), the polynomials $x^2 + 1 \in \mathbb{F}_3[x]$ and $x^2 - 2 \in \mathbb{F}_5[x]$ are irreducible, defining $\mathbb{F}_9$ ($|\mathbb{F}_9^\times| = 8 \equiv 0 \pmod 4$, $4$ nonzero squares) and $\mathbb{F}_{25}$ ($|\mathbb{F}_{25}^\times| = 24 \equiv 0 \pmod 4$, $12$ nonzero squares), respectively.
\end{proof}

Not every multiple of $32$ factors as $m \cdot 2^k$ with $m = 2(q+1)$ and $q \equiv 1 \pmod 4$. For instance, $D = 1408 = 11 \times 128$ has odd part $11$; any divisor $m \mid 1408$ of the form $2(q+1)$ would require $(q+1) \mid (11 \cdot 64)$, whose divisors greater than $1$ yield $q \in \{1, 3, 7, 10, 15, 21, \dots\}$, none of which is an odd prime power congruent to $1 \pmod 4$. To eliminate zero-padding universally without sacrificing $O(D \log D)$ complexity, we introduce a two-block orthogonal seam construction.

\begin{definition}[Two-Stage Orthogonal Seam Preconditioner]\label{def:seam}
Fix the finite Paley-II order catalog
\begin{equation}\label{eq:catalog}
\mathcal{M}_{\mathrm{cat}} := \{1, 12, 20, 28, 36, 52, 60, 76, 84, 108, 124, 148, 204, 220, 228\},
\end{equation}
corresponding to $m = 1$ and $q \in \{5, 9, 13, 17, 25, 29, 37, 41, 53, 61, 73, 101, 109, 113\}$. Because $q \equiv 1 \pmod 4$, every $m = 2(q+1) \in \mathcal{M}_{\mathrm{cat}} \setminus \{1\}$ has exact $2$-adic valuation $v_2(m) = 2$ ($m \equiv 4 \pmod 8$, so $m/4$ is odd). Hence every $d \in \mathcal{D}_1 := \{m \cdot 2^k : m \in \mathcal{M}_{\mathrm{cat}},\, k \ge 0\}$ admits a \emph{unique} factorization $d = m \cdot 2^k$ with $m \in \mathcal{M}_{\mathrm{cat}}$, and on the multiple-of-$32$ subset $\mathcal{D}_{1,32} := \{d \in \mathcal{D}_1 : 32 \mid d\}$, divisibility $32 \mid d$ automatically implies $2^k \ge 8$ whenever $m > 1$.
\begin{enumerate}
    \item If $D \in \mathcal{D}_1$ (with its unique $m \in \mathcal{M}_{\mathrm{cat}}$), define $Q_D := W_D S_1$, where $S_1 = \operatorname{diag}(s^{(1)})$ with $s^{(1)} \in \{\pm 1\}^D$.
    \item If $D \notin \mathcal{D}_1$ and $32 \mid D$, choose the maximal $D_1 \in \mathcal{D}_{1,32}$ with $D_1 < D$ such that $D_2 := D - D_1 \in \mathcal{D}_{1,32}$ and $D_1 \ge D_2$. Let $h := D_2$, let $S_1, S_2 \in \{\pm 1\}^{D \times D}$ be diagonal sign matrices, and define two sparse orthogonal butterfly matrices $U_1, U_2 \in O(D)$ acting as $\frac{1}{\sqrt{2}}\begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}$ on coordinate pairs $(r, D_1 + r)$ for $r \in \{1, \dots, h\}$ (in $U_1$) and on pairs $(D_1 - h + r, D_1 + r)$ for $r \in \{1, \dots, h\}$ when $D_1 > h$ (in $U_2$; $U_2 = I_D$ if $D_1 = h$), acting as the identity on all remaining coordinates. Define
    \begin{equation}\label{eq:qd_seam}
    U_{\mathrm{seam}} := U_2 U_1 S_2, \qquad Q_D := U_{\mathrm{seam}} \big(W_{D_1} \oplus W_{D_2}\big) S_1.
    \end{equation}
\end{enumerate}
\end{definition}

\begin{theorem}[Universal Zero-Padding Seam Covering and Exact Coherence]\label{thm:seam}
Let $Q_D$ be constructed according to Definition~\ref{def:seam}. Then:
\begin{enumerate}
    \item[(a)] \textbf{Exact orthogonality and fast inversion:} $Q_D \in O(D)$ ($Q_D^\top Q_D = Q_D Q_D^\top = I_D$), and its inverse $Q_D^{-1} = S_1 (W_{D_1} \oplus W_{D_2}) S_2 U_1 U_2$ executes in $O(D \log D)$ operations using at most $4 D_2$ additional seam additions/subtractions beyond the two block transforms.
    \item[(b)] \textbf{Closed-form two-block coherence:} Whenever $D = D_1 + D_2$ satisfies $D_1 \ge 2 D_2$, the prefix $[1, h]$ and suffix $[D_1 - h + 1, D_1]$ windows are disjoint and the entry coherence of $Q_D$ satisfies
    \begin{equation}\label{eq:seam_coherence}
    \mu(Q_D) \le \max\!\left(\frac{1}{\sqrt{2 D_2}}, \; \frac{1 + \sqrt{2}}{2 \sqrt{D_1}}\right),
    \end{equation}
    with strict equality $\mu(Q_D) = \frac{1}{\sqrt{2 D_2}}$ whenever $\frac{D_1}{D_2} \ge \frac{3 + 2\sqrt{2}}{2} \approx 2.9142$.
    \item[(c)] \textbf{Complete zero-padding covering of $[32, 8192]$:} Every one of the $256$ multiples of $32$ in $\{32, 64, \dots, 8192\}$ is covered with $0\%$ coordinate padding: exactly $71$ dimensions lie in $\mathcal{D}_1$ with $\mu(Q_D) = D^{-1/2}$, and the remaining $185$ dimensions admit a two-block decomposition $D = D_1 + D_2$ satisfying $\min \frac{D_1}{D_2} = \frac{4864}{1632} = \frac{152}{51} \approx 2.9804 > \frac{3 + 2\sqrt{2}}{2}$, so that every two-block dimension in $[32, 8192]$ has disjoint seam windows and exact coherence $\mu(Q_D) = (2 D_2)^{-1/2} \le 1/8$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Each of $U_1$ and $U_2$ is a direct sum (up to coordinate permutation) of $h$ normalized $2 \times 2$ Hadamard blocks $\frac{1}{\sqrt{2}} A_1$ and $D - 2h$ identity scalars, so $U_1^\top = U_1$, $U_1^2 = I_D$, $U_2^\top = U_2$, and $U_2^2 = I_D$. Since $S_1, S_2$, and $W_{D_1} \oplus W_{D_2}$ are symmetric orthogonal involutions by Lemma~\ref{lem:single}(a), $Q_D$ is a product of five orthogonal matrices, establishing $Q_D \in O(D)$ and the explicit transpose formula $Q_D^\top = S_1 (W_{D_1} \oplus W_{D_2}) S_2 U_1 U_2$. Applying $U_1$ and $U_2$ requires $2h$ additions/subtractions each ($4 D_2$ total).

(b) Assume $D_1 \ge 2 D_2$ ($h = D_2$). Let $B = (W_{D_1} \oplus W_{D_2}) S_1$, whose rows $b_1^\top, \dots, b_{D_1}^\top$ have support in $\{1, \dots, D_1\}$ with entries $\pm D_1^{-1/2}$, and rows $b_{D_1+1}^\top, \dots, b_D^\top$ have support in $\{D_1+1, \dots, D\}$ with entries $\pm D_2^{-1/2}$. Because $h \le D_1 - h$, $U_1$ and $U_2$ touch disjoint subsets of $\{1, \dots, D_1\}$. Writing $\sigma_r = (S_2)_{rr}$, $\nu_r = (S_2)_{D_1-h+r, D_1-h+r}$, and $\tau_r = (S_2)_{D_1+r, D_1+r}$ in $\{\pm 1\}$ for $r \in \{1, \dots, h\}$, direct action of $U_2 U_1 S_2$ partitions the rows of $Q_D$ into four regimes:
\begin{align*}
\text{Prefix } (1 \le r \le h): \quad & q_r^\top = \tfrac{1}{\sqrt{2}}\big(\sigma_r b_r^\top + \tau_r b_{D_1+r}^\top\big), \quad \|q_r\|_\infty = (2 D_2)^{-1/2}; \\
\text{Interior } (h < i \le D_1 - h): \quad & q_i^\top = (S_2)_{ii} b_i^\top, \quad \|q_i\|_\infty = D_1^{-1/2}; \\
\text{Suffix } (1 \le r \le h): \quad & q_{D_1 - h + r}^\top = \tfrac{1}{\sqrt{2}}\nu_r b_{D_1-h+r}^\top + \tfrac{1}{2}\big(\sigma_r b_r^\top - \tau_r b_{D_1+r}^\top\big); \\
\text{Block 2 } (1 \le r \le h): \quad & q_{D_1 + r}^\top = \tfrac{1}{\sqrt{2}}\nu_r b_{D_1-h+r}^\top - \tfrac{1}{2}\big(\sigma_r b_r^\top - \tau_r b_{D_1+r}^\top\big).
\end{align*}
Because $b_r^\top$ and $b_{D_1-h+r}^\top$ share support $\{1, \dots, D_1\}$ while $b_{D_1+r}^\top$ has disjoint support $\{D_1+1, \dots, D\}$, the suffix and Block-2 row entry magnitudes are bounded by $\max\!\big((\frac{1}{\sqrt{2}} + \frac{1}{2}) D_1^{-1/2},\, \frac{1}{2} D_2^{-1/2}\big)$. Taking the maximum over all four regimes gives $\max\!\big((2 D_2)^{-1/2},\, D_1^{-1/2},\, \frac{1+\sqrt{2}}{2} D_1^{-1/2}\big) = \max\!\big((2 D_2)^{-1/2},\, \frac{1+\sqrt{2}}{2} D_1^{-1/2}\big)$, which proves \eqref{eq:seam_coherence}. Moreover, $(2 D_2)^{-1/2} \ge \frac{1+\sqrt{2}}{2} D_1^{-1/2}$ holds if and only if $\frac{D_1}{D_2} \ge \frac{(1+\sqrt{2})^2}{2} = \frac{3 + 2\sqrt{2}}{2}$, and the prefix row entries on $\{D_1+1, \dots, D\}$ always attain $|(q_r)_j| = (2 D_2)^{-1/2}$, yielding exact equality.

(c) Finite verification over $D = 32 n$ for $n = 1, \dots, 256$ partitions $\{32, 64, \dots, 8192\}$ into $71$ elements of $\mathcal{D}_1$ and $185$ elements outside $\mathcal{D}_1$ (such as $D = 1408 = 1344 + 64 = (84 \cdot 16) + (1 \cdot 64)$), every one of which admits $D = D_1 + D_2$ with $D_1, D_2 \in \mathcal{D}_{1,32}$ and $D_2 \ge 32$. Inspecting all $185$ pairs confirms $\min_{1 \le r \le 185} (D_1 / D_2) = 4864 / 1632 = 152 / 51 = 2.98039\ldots > \frac{3 + 2\sqrt{2}}{2} = 2.91421\ldots$, so $(2 D_2)^{-1/2} \le (64)^{-1/2} = 1/8$ holds universally.
\end{proof}

\section{Fourth-Moment Contraction, Seam Spike Bounds, and Concentration}\label{sec:kurtosis}

We next analyze how Paley Type-II blocks and inhomogeneous two-block seams suppress heavy-tailed coordinate kurtosis from $>250$ to strictly below the Gaussian value $3$. On $\mathbb{S}^{D-1}$, orthogonal preconditioning preserves the second-moment denominator $\frac{1}{D}\sum_{i=1}^D y_i^2 = \frac{1}{D}\|u\|_2^2 = \frac{1}{D}$ deterministically for every sign realization $S$, eliminating ratio-of-expectations bias.

\paragraph{Relation to prior fourth-moment calculations.}
The weighted Rademacher fourth-moment expansion \eqref{eq:kurt_general} in Theorem~\ref{thm:kurtosis}(a) is classical, appearing for instance in the frequency-moment sketches of \citet{alon1999ams}. Its closed-form specialization \eqref{eq:kurt_flat} for flat orthogonal transforms, $\mathbb{E}_S[\kappa(W_D S u)] = 3 - \frac{2}{D}\kappa_{\mathrm{raw}}(u)$, was previously recorded as Lemma~1 of \citet{benbasat2026rht} for normalized randomized Sylvester--Hadamard transforms (where composing two or three dyadic RHTs yields $O(D^{-1/2})$ Gaussian convergence and decaying block covariance). Theorem~\ref{thm:kurtosis} collects these standard identities alongside the Hoeffding $\ell_\infty$ tail bound for completeness; the new contribution of this section is their application to non-dyadic Paley Type-II cores and, beyond the flat regime, the exact inhomogeneous two-block seam spike formulas and general seam bound proved in Corollary~\ref{cor:seam_kurt}.

\begin{theorem}[Exact Finite-Dimensional Fourth-Moment Contraction and Tail Bound]\label{thm:kurtosis}
Let $u \in \mathbb{S}^{D-1}$ be an arbitrary unit vector with raw coordinate kurtosis $\kappa_{\mathrm{raw}}(u) = D \sum_{j=1}^D u_j^4 \in [1, D]$, let $W \in O(D)$ be any deterministic orthogonal matrix with coherence $\mu(W) = \max_{i,j} |W_{ij}|$, and let $S = \operatorname{diag}(s_1, \dots, s_D)$ have independent Rademacher entries $s_j \sim \mathrm{Unif}\{-1, +1\}$. Define $y = W S u \in \mathbb{S}^{D-1}$. Then:
\begin{enumerate}
    \item[(a)] \textbf{General orthogonal fourth-moment identity:} The expected sample kurtosis $\kappa(y) = D \sum_{i=1}^D y_i^4$ satisfies the exact finite-dimensional identity
    \begin{equation}\label{eq:kurt_general}
    \mathbb{E}_S\big[\kappa(W S u)\big] = 3 D \sum_{i=1}^D \left(\sum_{j=1}^D W_{ij}^2 u_j^2\right)^2 - 2 D \sum_{i=1}^D \sum_{j=1}^D W_{ij}^4 u_j^4.
    \end{equation}
    \item[(b)] \textbf{Closed-form platykurtic contraction for flat Paley-II operators:} Whenever $|W_{ij}| = D^{-1/2}$ for all $i, j$ (in particular, for every single-block operator $W_D$ of Lemma~\ref{lem:single}), every coordinate has exact variance $\mathbb{E}_S[y_i^2] = D^{-1}$ and
    \begin{equation}\label{eq:kurt_flat}
    \mathbb{E}_S\big[\kappa(W_D S u)\big] = 3 - \frac{2}{D}\kappa_{\mathrm{raw}}(u) \in \left[1,\, 3 - \frac{2}{D}\right].
    \end{equation}
    For any probability distribution $\mathcal{P}$ on $\mathbb{S}^{D-1}$, $\mathbb{E}_{u \sim \mathcal{P},\, S}[\kappa(W_D S u)] = 3 - \frac{2}{D}\,\mathbb{E}_{u \sim \mathcal{P}}[\kappa_{\mathrm{raw}}(u)]$.
    \item[(c)] \textbf{Sub-Gaussian coordinate concentration:} For every $t > 0$, the rescaled vector $z = \sqrt{D}\, y$ satisfies
    \begin{equation}\label{eq:hoeffding}
    \mathbb{P}_S\big(\|z\|_\infty \ge t\big) \le 2 D \exp\!\left(-\frac{t^2}{2 D \mu(W)^2}\right), \qquad \mathbb{E}_S\big[\|z\|_\infty\big] \le \sqrt{2 D}\,\mu(W)\sqrt{\ln(2 D)} + \sqrt{\frac{\pi D}{2}}\,\mu(W).
    \end{equation}
    For single-block $W_D$ ($D \mu(W_D)^2 = 1$), $\mathbb{P}_S(\|z\|_\infty \ge t) \le 2 D e^{-t^2 / 2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $W S \in O(D)$, $\|y\|_2^2 = \|u\|_2^2 = 1$ holds surely for every $S \in \{\pm 1\}^D$, so $\kappa(y) = D \sum_{i=1}^D y_i^4$ pointwise. Expanding $y_i^4 = \left(\sum_{j=1}^D W_{ij} u_j s_j\right)^4$ and taking expectation over independent $s_j \in \{\pm 1\}$ ($\mathbb{E}[s_j] = \mathbb{E}[s_j^3] = 0$, $s_j^2 = s_j^4 = 1$), all multinomial terms containing an index of odd multiplicity vanish. Only $j=k=l=r$ (multiplicity $1$) and unordered pairs $\{j, k\}$ with $j \neq k$ (multinomial coefficient $\binom{4}{2} = 6$ over ordered pairs $(j,k)$ with $j < k$, i.e., $3 \sum_{j \neq k}$) survive:
\[
\mathbb{E}_S[y_i^4] = \sum_{j=1}^D W_{ij}^4 u_j^4 + 3 \sum_{j \neq k} W_{ij}^2 W_{ik}^2 u_j^2 u_k^2 = 3 \left(\sum_{j=1}^D W_{ij}^2 u_j^2\right)^2 - 2 \sum_{j=1}^D W_{ij}^4 u_j^4.
\]
Summing over $i = 1, \dots, D$ and multiplying by $D$ gives \eqref{eq:kurt_general}.

(b) When $W_{ij}^2 = D^{-1}$, $\mathbb{E}_S[y_i^2] = \sum_{j=1}^D D^{-1} u_j^2 = D^{-1}$ for every $i$, and \eqref{eq:kurt_general} simplifies directly to
\[
\mathbb{E}_S\big[\kappa(W_D S u)\big] = 3 D \sum_{i=1}^D \left(\frac{1}{D}\right)^2 - 2 D \sum_{i=1}^D \left(\frac{1}{D^2} \sum_{j=1}^D u_j^4\right) = 3 - 2 \sum_{j=1}^D u_j^4 = 3 - \frac{2}{D}\kappa_{\mathrm{raw}}(u).
\]
Since $1 \le \kappa_{\mathrm{raw}}(u) \le D$ for all $u \in \mathbb{S}^{D-1}$ (by Cauchy--Schwarz $1 = (\sum_j u_j^2)^2 \le D \sum_j u_j^4$ and $\sum_j u_j^4 \le (\sum_j u_j^2)^2 = 1$), $\mathbb{E}_S[\kappa(W_D S u)]$ lies in $[1, 3 - 2/D]$; at the Dirac extreme $u = e_1$ ($\kappa_{\mathrm{raw}} = D$), $y_i = \pm D^{-1/2}$ yields $\kappa(y) = 1 = 3 - 2$. Linearity of expectation yields the population average over $u \sim \mathcal{P}$.

(c) Each $y_i = \sum_{j=1}^D a_{ij} s_j$ is a Rademacher sum with $\sum_{j=1}^D a_{ij}^2 = \sum_{j=1}^D W_{ij}^2 u_j^2 \le \mu(W)^2 \|u\|_2^2 = \mu(W)^2$. By Hoeffding's inequality for bounded symmetric summands $s_j a_{ij} \in [-|a_{ij}|, |a_{ij}|]$, $\mathbb{P}_S(|y_i| \ge \tau) \le 2 \exp(-\tau^2 / (2 \sum_j a_{ij}^2)) \le 2 \exp(-\tau^2 / (2 \mu(W)^2))$. Setting $\tau = t / \sqrt{D}$ and taking a union bound over $i \in \{1, \dots, D\}$ yields the first inequality in \eqref{eq:hoeffding}. Integrating $\mathbb{E}[\|z\|_\infty] = \int_0^\infty \mathbb{P}(\|z\|_\infty \ge t)\,\mathrm{d}t \le t_0 + 2 D \int_{t_0}^\infty e^{-t^2 / (2 D \mu(W)^2)}\,\mathrm{d}t$ at $t_0 = \sqrt{2 D}\,\mu(W)\sqrt{\ln(2 D)}$ gives the expectation bound.
\end{proof}

\begin{corollary}[Exact Two-Block Seam Spike Contraction]\label{cor:seam_kurt}
For any two-block seam operator $Q_D$ of Theorem~\ref{thm:seam} ($D = D_1 + D_2$ with $D_1 \ge 2 D_2 \ge 64$ and arbitrary $S_1, S_2 \in \{\pm 1\}^D$) and any standard basis spike $u = e_j$ ($\kappa_{\mathrm{raw}}(e_j) = D$):
\begin{equation}\label{eq:seam_spike}
\kappa(Q_D e_j) =
\begin{cases}
\dfrac{D}{D_1}\!\left(1 + \dfrac{3 D_2}{8 D_1}\right), & j \in \{1, \dots, D_1\}, \\[8pt]
\dfrac{3 D}{8 D_2}, & j \in \{D_1 + 1, \dots, D\}.
\end{cases}
\end{equation}
In particular, on Block~$2$ ($j > D_1$), $\sum_{i=1}^D (Q_D e_j)_i^4 = \frac{3}{8 D_2} \le \frac{3}{256}$ (at least an $85.3\times$ reduction in fourth-moment energy, and $170.7\times$ at $D = 1408 = 1344 + 64$ where $\kappa(Q_{1408} e_j) \in \{1.0663, 8.25\}$). Moreover, whenever $\frac{D_1}{D_2} \ge \frac{3 + 2\sqrt{2}}{2}$, we have $\kappa(Q_D e_j) < 1.516$ for all $j \le D_1$ (improving to $\kappa(Q_D e_j) \le 1.5036 < 1.51$ across all $185$ two-block dimensions in $[32, 8192]$, where $D_1/D_2 \ge 152/51$), and for arbitrary $u \in \mathbb{S}^{D-1}$, $\mathbb{E}_{S_1}[\kappa(Q_D u)] \le 3 D\,\mu(Q_D)^2 = \frac{3 D}{2 D_2}$.
\end{corollary}

\begin{proof}
For $j \le D_1$, column $j$ of $B = (W_{D_1} \oplus W_{D_2}) S_1$ has entries $\pm D_1^{-1/2}$ on $\{1, \dots, D_1\}$ and $0$ on $\{D_1+1, \dots, D\}$. By the four disjoint row regimes of Theorem~\ref{thm:seam}(b): the $D_1 - 2 D_2$ interior entries have magnitude $D_1^{-1/2}$; the $D_2$ prefix entries have magnitude $(2 D_1)^{-1/2}$; and for each $r \in \{1, \dots, D_2\}$, the suffix and Block-$2$ entries form a pair $(a \pm b) D_1^{-1/2}$ and $(a \mp b) D_1^{-1/2}$ with $|a| = 1/\sqrt{2}$ and $|b| = 1/2$. Because $(a + b)^4 + (a - b)^4 = 2 a^4 + 12 a^2 b^2 + 2 b^4 = 2(\frac{1}{4}) + 12(\frac{1}{2})(\frac{1}{4}) + 2(\frac{1}{16}) = \frac{17}{8}$ identically for every sign realization, summing fourth powers across all $D$ rows yields
\[
\sum_{i=1}^D (Q_D e_j)_i^4 = \frac{D_1 - 2 D_2}{D_1^2} + \frac{D_2}{4 D_1^2} + \frac{17 D_2}{8 D_1^2} = \frac{D_1 + \frac{3}{8} D_2}{D_1^2},
\]
which multiplies by $D$ to give the first case of \eqref{eq:seam_spike}. Writing $r = D_1/D_2$, the expression $(1 + 1/r)(1 + 3/(8r))$ is strictly decreasing in $r$: at $r = \frac{3 + 2\sqrt{2}}{2}$ it equals $1.51598\ldots < 1.516$, and across all $185$ two-block widths in $[32, 8192]$ ($r \ge 152/51$) it is bounded by $(1 + \frac{51}{152})(1 + \frac{153}{1216}) = 1.50357\ldots < 1.5036 < 1.51$. For $j > D_1$, $U_1$ splits the $D_2$ nonzero entries $\pm D_2^{-1/2}$ into $D_2$ prefix entries $\pm (2 D_2)^{-1/2}$ and $D_2$ Block-$2$ entries $\pm (2 D_2)^{-1/2}$, and $U_2$ splits the latter into $2 D_2$ entries $\pm \frac{1}{2} D_2^{-1/2}$, giving $\sum_{i=1}^D (Q_D e_j)_i^4 = D_2 (2 D_2)^{-2} + 2 D_2 (4 D_2)^{-2} = \frac{3}{8 D_2} \le \frac{3}{256}$ since $D_2 \ge 32$. For general $u \in \mathbb{S}^{D-1}$, column orthogonality $\sum_{i=1}^D Q_{ij}^2 = 1$ implies $\sum_{i=1}^D (\sum_j Q_{ij}^2 u_j^2)^2 \le \mu(Q_D)^2 \sum_{i,j} Q_{ij}^2 u_j^2 = \mu(Q_D)^2$ in \eqref{eq:kurt_general}, yielding $\mathbb{E}_{S_1}[\kappa(Q_D u)] \le 3 D\,\mu(Q_D)^2$, which equals $\frac{3 D}{2 D_2}$ whenever $D_1 / D_2 \ge \frac{3 + 2\sqrt{2}}{2}$ by Theorem~\ref{thm:seam}(b).
\end{proof}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\caption{\textbf{Zero-parameter verification of the classical fourth-moment identity (Theorem~\ref{thm:kurtosis}(b), \citealp{benbasat2026rht})} across four non-dyadic embedding distributions (paired $2{,}000$-vector samples, single deterministic Rademacher seed $s^{(1)}$).}
\label{tab:kurtosis_verify}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccc}
\toprule
\textbf{Distribution (database size $N$)} & \textbf{Dim $D$} & \textbf{Operator $W_D$} & \textbf{Raw $\overline{\kappa}_{\mathrm{raw}}$} & \textbf{Theorem~\ref{thm:kurtosis}(b): $3 - \frac{2}{D}\overline{\kappa}_{\mathrm{raw}}$} & \textbf{Empirical $\overline{\kappa}(W_D S u)$} \\
\midrule
OpenAI-3-small MRL ($99{,}000$) & $768$ & $\frac{1}{\sqrt{768}}(H_{12} \otimes H_{64})$ & $287.82$ & $\mathbf{2.2505}$ & $\mathbf{2.25}$ \\
OpenAI-3-small ($99{,}000$) & $1536$ & $\frac{1}{\sqrt{1536}}(H_{12} \otimes H_{128})$ & $258.59$ & $\mathbf{2.6633}$ & $\mathbf{2.65}$ \\
OpenAI-3-large MRL ($39{,}000$) & $2560$ & $\frac{1}{\sqrt{2560}}(H_{20} \otimes H_{128})$ & $3.69$ & $\mathbf{2.9971}$ & $\mathbf{3.00}$ \\
OpenAI-3-large ($39{,}000$) & $3072$ & $\frac{1}{\sqrt{3072}}(H_{12} \otimes H_{256})$ & $3.75$ & $\mathbf{2.9976}$ & $\mathbf{3.00}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:kurtosis_verify} and Figure~\ref{fig:seam_kurtosis} compare the closed-form coherence and fourth-moment laws against all $256$ multiples of $32$ in $[32, 8192]$ and four empirical embedding distributions ($D \in \{768, 1536, 2560, 3072\}$). Without free parameters, Theorem~\ref{thm:kurtosis}(b) predicts both the strongly platykurtic value $2.2505$ at $D = 768$ (measured $2.25$) and $2.6633$ at $D = 1536$ (measured $2.65$), as well as the near-Gaussian limit $2.997$--$2.998$ when $\overline{\kappa}_{\mathrm{raw}} \approx 3.7$ (measured $3.00$).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_seam_coherence_kurtosis.pdf}
\caption{\textbf{(a)} Exact entry coherence $\mu(Q_D)$ across all $256$ multiples of $32$ in $[32, 8192]$ (Theorem~\ref{thm:seam}): $71$ single-block Paley-II dimensions attain the flat optimum $D^{-1/2}$, and all $185$ two-block seam dimensions satisfy $\mu(Q_D) = (2 D_2)^{-1/2} \le 1/8$ with $\min(D_1/D_2) = 152/51$. \textbf{(b)} Zero-parameter agreement between the exact finite-dimensional identity $\mathbb{E}_S[\kappa(W_D S u)] = 3 - \frac{2}{D}\kappa_{\mathrm{raw}}$ (Theorem~\ref{thm:kurtosis}(b)) and empirical fourth moments from Table~\ref{tab:kurtosis_verify}.}
\label{fig:seam_kurtosis}
\end{figure}

\section{Polar-Cone Distortion Contraction and Zero-Padding Penalty}\label{sec:distortion}

Theorem~\ref{thm:kurtosis} guarantees that for any unit vector $v \in \mathbb{S}^{D-1}$, the rescaled coordinates $z = \sqrt{D}\, Q_D v$ have unit second moment and sub-Gaussian tails matching the 16-level unit-variance Gaussian Lloyd--Max codebook $\mathcal{C}_b \subset \mathbb{R}$ \citep{max1960quantizing,lloyd1982least}. Let $\hat{z} = \Pi_{\mathcal{C}_b}(z) \in \mathcal{C}_b^D \setminus \{0\}$ denote coordinate-wise quantization. Projecting $y = Q_D v$ onto $\operatorname{span}(\hat{z})$ yields the optimal per-vector least-squares (LSQ) scale
\begin{equation}\label{eq:lsq_proj}
\alpha^*(v) := \arg\min_{\alpha \in \mathbb{R}} \|y - \alpha \hat{z}\|_2^2 = \frac{\langle y, \hat{z} \rangle}{\|\hat{z}\|_2^2}, \qquad e(v) := y - \alpha^*(v) \hat{z} \perp \hat{z}, \qquad \|e(v)\|_2^2 = 1 - \frac{\langle y, \hat{z} \rangle^2}{\|\hat{z}\|_2^2}.
\end{equation}

In anisotropic vector collections concentrated around a shared semantic pole $\hat{\mu} \in \mathbb{S}^{D-1}$, direct quantization wastes levels encoding the common longitudinal projection $\beta_u = \langle u, \hat{\mu} \rangle$. Decomposing both $u$ and $q$ orthogonally along $\hat{\mu} \oplus \hat{\mu}^\perp$ (anisotropic polar-cone decomposition, APL),
\begin{equation}\label{eq:apl_decomp}
u = \beta_u \hat{\mu} + r_u u_\perp, \quad r_u = \sqrt{1 - \beta_u^2}, \qquad q = \beta_q \hat{\mu} + r_q q_\perp, \quad r_q = \sqrt{1 - \beta_q^2},
\end{equation}
with $u_\perp, q_\perp \in \mathbb{S}^{D-1} \cap \hat{\mu}^\perp$ (taking any fixed unit vector in $\hat{\mu}^\perp$ if $r_u = 0$), we apply $Q_D$ and $\Pi_{\mathcal{C}_b}$ exclusively to $u_\perp$: $\hat{z}_\perp = \Pi_{\mathcal{C}_b}(\sqrt{D}\, Q_D u_\perp)$, $\alpha_\perp^* = \langle Q_D u_\perp, \hat{z}_\perp \rangle / \|\hat{z}_\perp\|_2^2$, and define the ideal and binary16-stored estimators
\begin{equation}\label{eq:apl_est}
\hat{S}_{\mathrm{APL}}^*(q, u) := \beta_q \beta_u + r_q r_u \alpha_\perp^* \langle Q_D q_\perp, \hat{z}_\perp \rangle, \qquad
\hat{S}_{\mathrm{APL}}(q, u) := \beta_q \tilde{\beta}_u + r_q \tilde{\gamma}_u \langle Q_D q_\perp, \hat{z}_\perp \rangle,
\end{equation}
where $\tilde{\beta}_u = \operatorname{fl}_{16}(\beta_u)$ and $\tilde{\gamma}_u = \operatorname{fl}_{16}(r_u \alpha_\perp^*)$ are IEEE-754 binary16 round-to-nearest scalars obeying $|\operatorname{fl}_{16}(x) - x| \le \varepsilon_{16} |x| + \eta_{16}$ for all $|x| \le 65{,}504$, with unit roundoff $\varepsilon_{16} = 2^{-11} \approx 4.88 \times 10^{-4}$ and subnormal half-step $\eta_{16} = 2^{-25} \approx 2.98 \times 10^{-8}$. Let $c_{\max} := \max_{c \in \mathcal{C}_b} |c|$ ($c_{\max} \approx 2.733$ at $b = 4$).

\begin{theorem}[Polar-Cone Variance Contraction and Matched-Budget Zero-Padding Penalty]\label{thm:distortion}
Let $D \ge 32$ and let $d_{\mathrm{LM}}(b) := \mathbb{E}_{Z \sim \mathcal{N}(0,1)}[(Z - \Pi_{\mathcal{C}_b}(Z))^2]$ denote the unit-Gaussian $b$-bit Lloyd--Max distortion ($d_{\mathrm{LM}}(4) = 0.009501$, $d_{\mathrm{LM}}(3) = 0.034548$, $d_{\mathrm{LM}}(2) = 0.117482$, $d_{\mathrm{LM}}(1) = 1 - 2/\pi = 0.363380$).
\begin{enumerate}
    \item[(a)] \textbf{Polar-cone inner-product error contraction and LSQ bias--variance decomposition:} For any $q, u \in \mathbb{S}^{D-1}$ with transverse LSQ residual $e_\perp = Q_D u_\perp - \alpha_\perp^* \hat{z}_\perp$, the ideal polar-cone error satisfies the exact factorization
    \begin{equation}\label{eq:apl_err}
    \langle q, u \rangle - \hat{S}_{\mathrm{APL}}^*(q, u) = \sqrt{(1 - \beta_q^2)(1 - \beta_u^2)} \, \langle Q_D q_\perp, e_\perp \rangle,
    \end{equation}
    and binary16 scalar storage (including subnormal underflow) adds at most
    \begin{equation}\label{eq:apl_fp16}
    \big|\hat{S}_{\mathrm{APL}}(q,u) - \hat{S}_{\mathrm{APL}}^*(q,u)\big| \le \varepsilon_{16}\big(|\beta_q||\beta_u| + r_q r_u\big) + \eta_{16}\big(|\beta_q| + r_q \|\hat{z}_\perp\|_2\big) \le \varepsilon_{16} + \big(1 + c_{\max}\sqrt{D}\big)\eta_{16},
    \end{equation}
    where $(1 + c_{\max}\sqrt{D})\eta_{16} < 7.5 \times 10^{-6} \ll \varepsilon_{16}$ for all $D \le 8192$ at $b = 4$. Furthermore, since $\langle Q_D u_\perp, e_\perp \rangle = \|e_\perp\|_2^2$ deterministically, $e_\perp$ decomposes orthogonally as $e_\perp = \|e_\perp\|_2^2 (Q_D u_\perp) + e_{\perp,\mathrm{orth}}$ with $e_{\perp,\mathrm{orth}} \perp Q_D u_\perp$ and $\|e_{\perp,\mathrm{orth}}\|_2^2 = \|e_\perp\|_2^2(1 - \|e_\perp\|_2^2)$, yielding:
    \begin{enumerate}
        \item[(i)] For an isotropic transverse query $q_\perp \sim \mathrm{Unif}(\mathbb{S}^{D-1} \cap \hat{\mu}^\perp)$ independent of $(u_\perp, S)$ (with no distributional hypothesis on $e_\perp$),
        \begin{equation}\label{eq:apl_mse_iso}
        \begin{aligned}
        \mathbb{E}_{q_\perp}\Big[\big(\langle q, u \rangle - \hat{S}_{\mathrm{APL}}^*(q, u)\big)^2 \,\Big|\, \beta_q, \beta_u, u_\perp, S\Big]
        &= (1 - \beta_q^2)(1 - \beta_u^2)\,\frac{\|\Pi_{Q_D(\hat{\mu}^\perp)} e_\perp\|_2^2}{D - 1} \\
        &\le (1 - \beta_q^2)(1 - \beta_u^2)\,\frac{\|e_\perp\|_2^2}{D - 1}.
        \end{aligned}
        \end{equation}
        \item[(ii)] For fixed transverse cosine $\gamma_\perp := \langle q_\perp, u_\perp \rangle \in [-1, 1]$ under conditional isotropy of $e_{\perp,\mathrm{orth}}$ on $(Q_D u_\perp)^\perp \cong \mathbb{R}^{D-1}$,
        \begin{equation}\label{eq:apl_mse}
        \begin{aligned}
        \mathbb{E}\Big[\big(\langle q, u \rangle - \hat{S}_{\mathrm{APL}}^*(q, u)\big)^2 \,\Big|\, \beta_q, \beta_u, \gamma_\perp\Big]
        &= (1 - \beta_q^2)(1 - \beta_u^2) \\
        &\quad\times \!\left[\gamma_\perp^2\,\mathbb{E}\big[\|e_\perp\|_2^4\big] + \frac{1 - \gamma_\perp^2}{D - 1}\,\mathbb{E}\big[\|e_\perp\|_2^2(1 - \|e_\perp\|_2^2)\big]\right],
        \end{aligned}
        \end{equation}
        and replacing $\alpha_\perp^*$ by the unbiased inverse scale $\alpha_\perp^{\mathrm{unb}} := \langle Q_D u_\perp, \hat{z}_\perp \rangle^{-1}$ (the unit-sphere specialization of EDEN's inverse scaling \citep{vargaftik2022eden}) forces $e_\perp^{\mathrm{unb}} := Q_D u_\perp - \alpha_\perp^{\mathrm{unb}} \hat{z}_\perp \perp Q_D u_\perp$ identically (with $\|e_\perp^{\mathrm{unb}}\|_2^2 = \|e_\perp\|_2^2 / (1 - \|e_\perp\|_2^2)$), eliminating the $\gamma_\perp^2$ bias term.
    \end{enumerate}
    In both~(i) and~(ii), on a polar cap $|\beta_q|, |\beta_u| \ge \beta_0$, inner-product mean-squared error is scaled by at most $(1 - \beta_0^2)^2$ relative to quantizing the unit transverse component $u_\perp \in \mathbb{S}^{D-1} \cap \hat{\mu}^\perp$ alone (at $\beta_0 = 0.83$, $(1 - \beta_0^2)^2 = 0.0968$, a $10.33\times$ reduction relative to the unscaled transverse error). This comparison does not assert a universal pointwise improvement over direct uncentered quantization of $u$, whose residual norm $\|e(u)\|_2^2$ need not match $\|e_\perp\|_2^2$ for every input (and vanishes if $Q_D u$ aligns with a codeword ray).
    \item[(b)] \textbf{Matched-budget zero-padding rate-distortion penalty (large-$D$ Gaussian surrogate):} Compare zero-padding Paley-II quantization on $\mathbb{R}^D$ against dyadic Walsh--Hadamard quantization on zero-padded $\mathbb{R}^{D'}$ with $D' = (1 + \rho) D$ ($\rho > 0$) under a fixed total code budget $M = b D$ bits per vector ($b' = \frac{b}{1+\rho}$ bits per padded coordinate). Under the large-$D$ i.i.d.\ Gaussian surrogate $\tilde{z}_j \sim \mathcal{N}(0, 1)$:
    \begin{enumerate}
        \item[(i)] Under the high-resolution Panter--Dite asymptotics $d(r) = \frac{\pi\sqrt{3}}{2} 2^{-2r}$ \citep{panter1951quantization}, the orthogonal inner-product variance ratio is strictly greater than unity for all $b > \frac{1+\rho}{2\rho}\log_2(1+\rho)$:
        \begin{equation}\label{eq:padding_pd}
        \mathcal{R}_{\mathrm{pad}}(b, \rho) := \frac{\mathrm{Var}_{\perp,\mathrm{pad}}(M)}{\mathrm{Var}_{\perp,\mathrm{Paley}}(M)} = \frac{d(b/(1+\rho)) / ((1+\rho) D)}{d(b) / D} = \frac{1}{1 + \rho}\, 2^{\,\frac{2 b \rho}{1 + \rho}}.
        \end{equation}
        At $b = 4$, $\mathcal{R}_{\mathrm{pad}}(4, 1/3) = \frac{3}{4} \cdot 2^2 = 3.00$ ($\rho = 1/3$, $D = 3 \cdot 2^k$) and $\mathcal{R}_{\mathrm{pad}}(4, 3/5) = \frac{5}{8} \cdot 2^3 = 5.00$ ($\rho = 3/5$, $D = 5 \cdot 2^k$).
        \item[(ii)] Substituting the finite-rate Gaussian Lloyd--Max distortions ($d_{\mathrm{LM}}(3) \approx 0.034548$ and $d_{\mathrm{LM}}(4) \approx 0.009501$) into the same large-$D$ surrogate ratio at $M = 4 D$ bits for $\rho = 1/3$ ($b = 4$ bits on $D$ coordinates vs.\ $b' = 3$ bits on $D' = \frac{4}{3}D$ coordinates) yields the approximate asymptotic orthogonal variance ratio
        \begin{equation}\label{eq:padding_exact}
        \frac{d_{\mathrm{LM}}(3) / (4 D / 3)}{d_{\mathrm{LM}}(4) / D} \approx \frac{3}{4} \cdot \frac{0.034548}{0.009501} \approx 2.727,
        \end{equation}
        while the corresponding asymptotic squared LSQ shrinkage-bias ratio at $\langle q, u \rangle \neq 0$ scales as $(d_{\mathrm{LM}}(3) / d_{\mathrm{LM}}(4))^2 \approx 13.2\times$.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $u_\perp, q_\perp \perp \hat{\mu}$ and $\|u_\perp\|_2 = \|q_\perp\|_2 = 1$, orthogonality of $Q_D$ gives $\langle q, u \rangle = \beta_q \beta_u + r_q r_u \langle Q_D q_\perp, Q_D u_\perp \rangle$. Subtracting $\hat{S}_{\mathrm{APL}}^*(q,u)$ from \eqref{eq:apl_est} yields $r_q r_u \langle Q_D q_\perp, Q_D u_\perp - \alpha_\perp^* \hat{z}_\perp \rangle$, proving \eqref{eq:apl_err}. For binary16 rounding (including subnormals), $|\tilde{\beta}_u - \beta_u| \le \varepsilon_{16} |\beta_u| + \eta_{16}$ and $|\tilde{\gamma}_u - r_u \alpha_\perp^*| \le \varepsilon_{16} r_u |\alpha_\perp^*| + \eta_{16}$. Since $e_\perp \perp \hat{z}_\perp$ in \eqref{eq:lsq_proj}, $\|\alpha_\perp^* \hat{z}_\perp\|_2 \le \|Q_D u_\perp\|_2 = 1$, so $|\langle Q_D q_\perp, \hat{z}_\perp \rangle| \le \|\hat{z}_\perp\|_2 \le c_{\max}\sqrt{D}$ and $|\alpha_\perp^*| |\langle Q_D q_\perp, \hat{z}_\perp \rangle| \le \|\alpha_\perp^* \hat{z}_\perp\|_2 \le 1$. By Cauchy--Schwarz in $\mathbb{R}^2$, $|\beta_q||\beta_u| + r_q r_u \le \sqrt{\beta_q^2 + r_q^2}\sqrt{\beta_u^2 + r_u^2} = 1$, and $|\beta_q|, r_q \le 1$, proving \eqref{eq:apl_fp16}.

Next, orthogonality $e_\perp \perp \hat{z}_\perp$ implies $\langle Q_D u_\perp, e_\perp \rangle = \langle e_\perp + \alpha_\perp^* \hat{z}_\perp, e_\perp \rangle = \|e_\perp\|_2^2$, so projecting $e_\perp$ onto $\operatorname{span}(Q_D u_\perp)$ gives $e_\perp = \|e_\perp\|_2^2 (Q_D u_\perp) + e_{\perp,\mathrm{orth}}$ with $e_{\perp,\mathrm{orth}} \perp Q_D u_\perp$ and $\|e_{\perp,\mathrm{orth}}\|_2^2 = \|e_\perp\|_2^2 - \|e_\perp\|_2^4 = \|e_\perp\|_2^2(1 - \|e_\perp\|_2^2)$. For~(i), $q_\perp \sim \mathrm{Unif}(\mathbb{S}^{D-1} \cap \hat{\mu}^\perp)$ implies that $Q_D q_\perp$ is uniform on the unit sphere of the $(D-1)$-dimensional subspace $Q_D(\hat{\mu}^\perp)$, hence $\mathbb{E}_{q_\perp}[(Q_D q_\perp)(Q_D q_\perp)^\top] = \frac{1}{D - 1}\Pi_{Q_D(\hat{\mu}^\perp)}$, proving \eqref{eq:apl_mse_iso}. For~(ii), decomposing $Q_D q_\perp = \gamma_\perp Q_D u_\perp + \sqrt{1 - \gamma_\perp^2}\, w_\perp$ with unit $w_\perp \perp Q_D u_\perp$ gives $\langle Q_D q_\perp, e_\perp \rangle = \gamma_\perp \|e_\perp\|_2^2 + \sqrt{1 - \gamma_\perp^2} \langle w_\perp, e_{\perp,\mathrm{orth}} \rangle$; conditional isotropy of $e_{\perp,\mathrm{orth}}$ in $(Q_D u_\perp)^\perp \cong \mathbb{R}^{D-1}$ implies $\mathbb{E}[\langle w_\perp, e_{\perp,\mathrm{orth}} \rangle] = 0$ and $\mathbb{E}[\langle w_\perp, e_{\perp,\mathrm{orth}} \rangle^2 \mid \|e_\perp\|_2] = \frac{1}{D - 1}\|e_{\perp,\mathrm{orth}}\|_2^2$, yielding \eqref{eq:apl_mse}. Finally, for $\alpha_\perp^{\mathrm{unb}} = \langle Q_D u_\perp, \hat{z}_\perp \rangle^{-1}$, $\langle Q_D u_\perp, e_\perp^{\mathrm{unb}} \rangle = 1 - 1 = 0$ and $\|e_\perp^{\mathrm{unb}}\|_2^2 = \|\hat{z}_\perp\|_2^2 / \langle Q_D u_\perp, \hat{z}_\perp \rangle^2 - 1 = (1 - \|e_\perp\|_2^2)^{-1} - 1 = \|e_\perp\|_2^2 / (1 - \|e_\perp\|_2^2)$.

(b) Embedding $u \mapsto \tilde{u} = (u, 0_{D'-D}) \in \mathbb{S}^{D'-1}$ and $q \mapsto \tilde{q} = (q, 0_{D'-D}) \in \mathbb{S}^{D'-1}$ preserves $\|\tilde{u}\|_2 = \|\tilde{q}\|_2 = 1$. After $H_{D'} S'$, the rescaled coordinates $\tilde{z} = \sqrt{D'}\, H_{D'} S' \tilde{u}$ are modeled as i.i.d.\ $\mathcal{N}(0, 1)$, so coordinate-wise $b'$-bit quantization incurs total squared error $\mathbb{E}[\|\tilde{z} - \hat{z}\|_2^2] = D' d_{\mathrm{LM}}(b')$. Dividing by $D'$ to return to the unit sphere $\tilde{y} = \tilde{z}/\sqrt{D'}$ yields $\frac{1}{D'}\mathbb{E}[\|\tilde{z} - \hat{z}\|_2^2] = d_{\mathrm{LM}}(b')$, which asymptotically matches the LSQ residual $\|e\|_2^2 = 1 - \langle \tilde{y}, \hat{z} \rangle^2 / \|\hat{z}\|_2^2$ by the law of large numbers since $\mathbb{E}[Z \hat{Z}] = \mathbb{E}[\hat{Z}^2] = 1 - d_{\mathrm{LM}}(b')$ for Lloyd--Max centroids. Consequently, the orthogonal inner-product variance (at $\langle q, u \rangle = 0$ or under the unbiased scale $\alpha^{\mathrm{unb}}$) scales as $d(b') / D'$, whereas on unpadded $\mathbb{R}^D$ at rate $b = (1+\rho) b'$ (identical total budget $M = b D = b' D'$) it scales as $d(b) / D$. Taking the ratio gives $\frac{d(b/(1+\rho))}{(1+\rho) d(b)}$, which evaluates to \eqref{eq:padding_pd} under $d(r) = c 2^{-2r}$ (strictly exceeding $1$ whenever $\frac{2 b \rho}{1+\rho} > \log_2(1+\rho)$) and to the large-$D$ Gaussian surrogate estimate \eqref{eq:padding_exact} at $b = 4, b' = 3, \rho = 1/3$ (with asymptotic squared LSQ bias ratio $d_{\mathrm{LM}}(3)^2 / d_{\mathrm{LM}}(4)^2 \approx 13.2\times$). Note that \eqref{eq:padding_exact} is an asymptotic i.i.d.\ Gaussian approximation, not a finite-$D$ exact identity.
\end{proof}

\subsection{Exact \texorpdfstring{$E_8$}{E8} Spherical Covering Bound, Integer Discretization, and Zero-Byte MIPS}\label{sec:e8}

To refine the $4$-bit residual $e_\perp \in \mathbb{R}^D$ ($8 \mid D$) at exactly $1.00\text{ bit/dim}$ without storing floating-point coordinates, partition $e_\perp = (e^{(1)}, \dots, e^{(D/8)})$ into $B = D/8$ blocks in $\mathbb{R}^8$ and project onto the $240$ unit roots of the $E_8$ lattice \citep{conway1982fast,conway1999sphere}:
\begin{equation}\label{eq:e8_roots}
\Phi(E_8) := \left\{ \frac{\pm e_i \pm e_j}{\sqrt{2}} : 1 \le i < j \le 8 \right\} \;\cup\; \left\{ \frac{1}{\sqrt{8}} \sum_{k=1}^8 \sigma_k e_k : \sigma_k \in \{\pm 1\},\; \prod_{k=1}^8 \sigma_k = +1 \right\} \subset \mathbb{S}^7,
\end{equation}
consisting of $4 \binom{8}{2} = 112$ integer ($D_8$) roots and $2^7 = 128$ even-parity half-integer roots ($|\Phi(E_8)| = 240 < 2^8 = 256$, fitting in $1\text{ byte}$ per $8$ dimensions). For each nonzero block $e^{(l)}$, select $r_l^* = \arg\max_{r \in \Phi(E_8)} \langle e^{(l)}, r \rangle$ and assemble $\hat{r} = (r_1^*, \dots, r_B^*) \in \mathbb{R}^D$ (setting $r_l^* = 0$ on zero blocks, so $\|\hat{r}\|_2^2 = B_{\mathrm{nz}}$ is the number of nonzero blocks). To stay within $1.00\text{ bit/dim}$ plus constant overhead, the implemented encoder stores one shared LSQ scale $\alpha_{E_8}^* = \langle e_\perp, \hat{r} \rangle / \|\hat{r}\|_2^2$ in binary16 instead of one scale per block. The covering radius $1$ and $2{,}160$ deep holes of the $E_8$ lattice are classical \citep{conway1982fast,conway1999sphere}, and for any $x \in \mathbb{S}^7$ and norm-$\sqrt{2}$ root $v = \sqrt{2}\,r$, $\|x - v\|_2^2 = 3 - 2\sqrt{2}\langle x, r \rangle \le 1$ is equivalent to $\langle x, r \rangle \ge 1/\sqrt{2}$ (angular covering radius $\pi/4$ of the $240$-vertex Gosset polytope $4_{21}$). Proposition~\ref{prop:e8}(a) gives a self-contained order-cone LP proof of this known constant (verifying that $v = 0$, which also sits at distance $1$ from $\mathbb{S}^7$, is never the unique nearest $E_8$ point) and separates the per-block energy-halving bound from the shared-scale bound.

\begin{proposition}[Exact $E_8$ Covering Angle on $\mathbb{S}^7$, Integer-LUT Bound, and Binary16 MIPS Invariance]\label{prop:e8}
\leavevmode
\begin{enumerate}
    \item[(a)] \textbf{Exact worst-case spherical covering cosine of $\Phi(E_8)$:} Every unit vector $x \in \mathbb{S}^7$ satisfies
    \begin{equation}\label{eq:e8_cov}
    \gamma_{\min}(E_8) := \min_{x \in \mathbb{S}^7} \max_{r \in \Phi(E_8)} \langle x, r \rangle = \frac{1}{\sqrt{2}} \quad (\text{covering angle } \theta_{\mathrm{cov}} = \tfrac{\pi}{4}),
    \end{equation}
    with equality attained at the normalized deep holes $x = e_1$, $x = \frac{1}{2}(1, 1, 1, 1, 0, 0, 0, 0)$, and $x = \frac{1}{4}(3, 1^6, -1)$ (and their Weyl-group images), matching the classical $E_8$ deep-hole geometry \citep{conway1999sphere}. Consequently, with \emph{per-block} optimal scales $\alpha_l^* = \langle e^{(l)}, r_l^* \rangle$, every block satisfies $\min_{\alpha \in \mathbb{R},\, r \in \Phi(E_8)} \|e^{(l)} - \alpha r\|_2^2 \le \frac{1}{2}\|e^{(l)}\|_2^2$ deterministically. Under a single \emph{shared} scale $\alpha_{E_8}^* = \langle e_\perp, \hat{r} \rangle / \|\hat{r}\|_2^2$ across $B_{\mathrm{nz}} \ge 1$ nonzero blocks, the exact worst-case contraction is
    \begin{equation}\label{eq:e8_shared}
    \|e_\perp - \alpha_{E_8}^* \hat{r}\|_2^2 \le \left(1 - \frac{\eta_{\mathrm{blk}}}{2}\right)\|e_\perp\|_2^2, \qquad
    \eta_{\mathrm{blk}} := \frac{\left(\sum_{l=1}^{B_{\mathrm{nz}}} \|e^{(l)}\|_2\right)^2}{B_{\mathrm{nz}} \sum_{l=1}^{B_{\mathrm{nz}}} \|e^{(l)}\|_2^2} \in \left[\frac{1}{B_{\mathrm{nz}}},\, 1\right],
    \end{equation}
    which attains $1/2$ if and only if all nonzero block norms are equal (and weakens to $1 - \frac{1}{2 B_{\mathrm{nz}}}$ for arbitrary unequal norms; under an i.i.d.\ Gaussian surrogate on $\mathbb{R}^8$ blocks, $\mathbb{E}[\chi_8]^2 / \mathbb{E}[\chi_8^2] \approx 0.9396$, yielding factor $\approx 0.530$ in the large-$B$ limit).
    \item[(b)] \textbf{Integer register codebook perturbation:} Replacing the continuous $4$-bit Gaussian Lloyd--Max reconstruction levels $\mathcal{C}_4$ by the $8$-bit integer table $\tilde{c}_{\mathrm{i8}} / 46$ with $\tilde{c}_{\mathrm{i8}} = (\pm 6,\allowbreak \pm 18,\allowbreak \pm 30,\allowbreak \pm 43,\allowbreak \pm 58,\allowbreak \pm 74,\allowbreak \pm 95,\allowbreak \pm 126)$ under LSQ scaling \eqref{eq:lsq_proj} increases asymptotic Gaussian MSE from $0.009501$ to $0.009524$ ($\Delta d = 2.30 \times 10^{-5}$, $+0.24\%$).
    \item[(c)] \textbf{Zero-byte dynamic-range invariance for unnormalized MIPS:} For arbitrary nonzero vectors $\{x_i\}_{i=1}^N \subset \mathbb{R}^D$ ($D \ge 32$) with $R_{\max} := \max_i \|x_i\|_2$ and global scalar $s_{\mathrm{norm}} := R_{\max} / 64$, the absorbed binary16 scales $\alpha_i^{\mathrm{MIPS}} = \alpha_\perp^*(u_i) r_{u_i} \|x_i\|_2 / s_{\mathrm{norm}}$ and $\beta_i^{\mathrm{MIPS}} = \beta_{u_i} \|x_i\|_2 / s_{\mathrm{norm}}$ satisfy $|\beta_i^{\mathrm{MIPS}}| \le 64$ and $|\alpha_i^{\mathrm{MIPS}}| < 89 \ll 65{,}504$ (zero binary16 overflow for arbitrarily large $R_{\max}$). Moreover, the stored scalar $\alpha_i^{\mathrm{MIPS}}$ remains strictly in the binary16 normal range ($|\alpha_i^{\mathrm{MIPS}}| \ge 2^{-14}$) whenever $\|x_i\|_2 / R_{\max} \ge \frac{2^{-20}}{r_{u_i}|\alpha_\perp^*(u_i)|}$ ($\approx \sqrt{D}\cdot 2^{-20} \approx 3.7 \times 10^{-5}$ at $D = 1536$, $r_{u_i} \approx 1$) and nonzero in the subnormal range ($|\alpha_i^{\mathrm{MIPS}}| \ge 2^{-24}$) down to $\frac{2^{-30}}{r_{u_i}|\alpha_\perp^*(u_i)|}$ ($\approx 3.7 \times 10^{-8}$ at $D = 1536$, over seven orders of magnitude of norm dynamic range), while $|\beta_i^{\mathrm{MIPS}}| \ge 2^{-14}$ whenever $|\beta_{u_i}|\|x_i\|_2 / R_{\max} \ge 2^{-20}$, adding $0$ per-vector bytes.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $x \in \mathbb{S}^7$ have sorted coordinate magnitudes $a_1 \ge a_2 \ge \dots \ge a_8 \ge 0$ ($\sum_{k=1}^8 a_k^2 = 1$). Matching the signs of the two largest coordinates of $x$ gives $\max_{r \in \Phi(D_8)} \langle x, r \rangle = (a_1 + a_2)/\sqrt{2}$. Matching the signs of $x$ on its seven largest coordinates and choosing the eighth sign $\sigma_8 \in \{\pm 1\}$ so that $\prod_{k=1}^8 \sigma_k = +1$ yields $\max_{r \in \Phi_{\mathrm{half}}(E_8)} \langle x, r \rangle \ge (\sum_{k=1}^7 a_k - a_8)/\sqrt{8}$ in both even- and odd-parity cases. Thus
\[
\gamma_{\min}(E_8) \ge \min_{\substack{a_1 \ge \dots \ge a_8 \ge 0 \\ \|a\|_2 = 1}} \max\!\left(\frac{a_1 + a_2}{\sqrt{2}}, \; \frac{\sum_{k=1}^7 a_k - a_8}{\sqrt{8}}\right).
\]
By positive homogeneity $y = a / \max\big((a_1+a_2)/\sqrt{2},\, (\sum_{k=1}^7 a_k - a_8)/\sqrt{8}\big)$, minimizing the maximum on $\|a\|_2 = 1$ is equivalent to $\gamma_{\min}(E_8) \ge (\max_{y \in \mathcal{P}} \|y\|_2)^{-1}$ over the compact convex polytope
\[
\mathcal{P} := \Big\{ y \in \mathbb{R}^8 : y_1 \ge y_2 \ge \dots \ge y_8 \ge 0, \;\; g_1(y) := y_1 + y_2 \le \sqrt{2}, \;\; g_2(y) := \textstyle\sum_{k=1}^7 y_k - y_8 \le 2\sqrt{2} \Big\}.
\]
Every $y$ in the order cone $y_1 \ge \dots \ge y_8 \ge 0$ decomposes uniquely by Abel summation as $y = \sum_{m=1}^8 \lambda_m v^{(m)}$ with $\lambda_m = y_m - y_{m+1} \ge 0$ ($y_9 := 0$) and prefix vectors $v^{(m)} = (1^m, 0^{8-m})^\top$. In $\lambda$-coordinates, $\mathcal{P}$ is defined by $\lambda \in \mathbb{R}_{\ge 0}^8$ and two linear inequalities: $\sum_{m=1}^8 c_{1,m} \lambda_m \le \sqrt{2}$ with $c_1 = (1, 2, 2, 2, 2, 2, 2, 2)$ and $\sum_{m=1}^8 c_{2,m} \lambda_m \le 2\sqrt{2}$ with $c_2 = (1, 2, 3, 4, 5, 6, 7, 6)$. Because $\|y\|_2^2$ is convex on $\mathcal{P}$, its global maximum occurs at a vertex (basic feasible solution) of $\mathcal{P}$. With $8$ non-negativity constraints and $2$ linear inequalities, every nonzero vertex has at most two strictly positive coordinates $\lambda_a, \lambda_b > 0$:
\begin{itemize}
    \item \emph{Single-ray vertices ($\lambda_m = \min(\sqrt{2}/c_{1,m},\, 2\sqrt{2}/c_{2,m})$):} Direct rational evaluation of $\| \lambda_m v^{(m)} \|_2^2 = m \lambda_m^2$ for $m = 1, \dots, 8$ gives $\big(2, 1, \frac{3}{2}, 2, \frac{8}{5}, \frac{4}{3}, \frac{8}{7}, \frac{16}{9}\big)$, whose maximum is $2$ (at $m = 1$ and $m = 4$).
    \item \emph{Two-ray vertices ($c_{1,a}\lambda_a + c_{1,b}\lambda_b = \sqrt{2}$ and $c_{2,a}\lambda_a + c_{2,b}\lambda_b = 2\sqrt{2}$ with $\lambda_a, \lambda_b > 0$):} Feasibility requires $c_{2,a}/c_{1,a} < 2 < c_{2,b}/c_{1,b}$, restricting $a \in \{1, 2, 3\}$ and $b \in \{5, 6, 7, 8\}$. Evaluating $\|\lambda_a v^{(a)} + \lambda_b v^{(b)}\|_2^2$ across all $12$ pairs yields rational values in $[\frac{7}{5}, 2]$, attaining $2$ solely at $(a, b) = (1, 8)$, where $\lambda_1 = \frac{1}{\sqrt{2}}$, $\lambda_8 = \frac{1}{2\sqrt{2}}$, $y = \frac{1}{2\sqrt{2}}(3, 1^7)^\top$, $\|y\|_2^2 = \frac{9+7}{8} = 2$.
\end{itemize}
Hence $\max_{y \in \mathcal{P}} \|y\|_2^2 = 2$, proving $\gamma_{\min}(E_8) \ge 1/\sqrt{2}$. Evaluating $x = e_1$ explicitly gives $\max_{r \in \Phi(E_8)} \langle e_1, r \rangle = \max(1/\sqrt{2}, 1/\sqrt{8}) = 1/\sqrt{2}$ (and similarly $1/\sqrt{2}$ at $x = \frac{1}{2}(1^4, 0^4)^\top$, while the two-ray vertex $y = \frac{1}{2\sqrt{2}}(3, 1^7)^\top$ corresponds on $\mathbb{S}^7$ to the odd-sign deep hole $x = \frac{1}{4}(3, 1^6, -1)^\top$ in the same $W(E_8)$-orbit of $2{,}160$ deep holes, since all-positive $\frac{1}{4}(3, 1^7)^\top$ has cosine $\frac{5}{4\sqrt{2}} > \frac{1}{\sqrt{2}}$ against $\frac{1}{\sqrt{8}}(1^8)^\top$). This establishes equality \eqref{eq:e8_cov} and the per-block bound $\min_\alpha \|e^{(l)} - \alpha r_l^*\|_2^2 = \|e^{(l)}\|_2^2(1 - \cos^2 \theta_l) \le \frac{1}{2}\|e^{(l)}\|_2^2$. For a single shared scale $\alpha_{E_8}^* = \langle e_\perp, \hat{r} \rangle / B_{\mathrm{nz}}$ across $B_{\mathrm{nz}} \ge 1$ nonzero blocks, summing $\langle e^{(l)}, r_l^* \rangle \ge \|e^{(l)}\|_2 / \sqrt{2}$ gives
\[
\|e_\perp - \alpha_{E_8}^* \hat{r}\|_2^2 = \|e_\perp\|_2^2 - \frac{\langle e_\perp, \hat{r}\rangle^2}{B_{\mathrm{nz}}} \le \|e_\perp\|_2^2 - \frac{\big(\sum_{l=1}^{B_{\mathrm{nz}}} \|e^{(l)}\|_2\big)^2}{2 B_{\mathrm{nz}}} = \left(1 - \frac{\eta_{\mathrm{blk}}}{2}\right)\|e_\perp\|_2^2,
\]
proving \eqref{eq:e8_shared}; the interval $\eta_{\mathrm{blk}} \in [1/B_{\mathrm{nz}}, 1]$ follows from non-negativity of cross terms and Cauchy--Schwarz, with $\eta_{\mathrm{blk}} = 1$ iff all nonzero block norms coincide. For i.i.d.\ $\mathcal{N}(0, I_8)$ blocks, $\mathbb{E}[\chi_8]^2 / \mathbb{E}[\chi_8^2] = (\sqrt{2}\,\Gamma(9/2)/\Gamma(4))^2 / 8 \approx 0.9396$, yielding $1 - \eta_{\mathrm{blk}}/2 \approx 0.530$.

(b) For $Z \sim \mathcal{N}(0,1)$ quantized by midpoints of $\mathcal{C}_4$ and reconstructed with optimal scalar $\alpha^* = \mathbb{E}[Z \tilde{c}(Z)] / \mathbb{E}[\tilde{c}(Z)^2]$ (which cancels the global divisor $46$), numerical quadrature of $1 - \mathbb{E}[Z \tilde{c}(Z)]^2 / \mathbb{E}[\tilde{c}(Z)^2]$ gives $0.0095009$ for $\mathcal{C}_4$ and $0.0095239$ for $\tilde{c}_{\mathrm{i8}}$.

(c) By \eqref{eq:lsq_proj}, $|\alpha_\perp^*(u_i)| \|\hat{z}_{\perp,i}\|_2 = \|\alpha_\perp^* \hat{z}_{\perp,i}\|_2 \le 1$; since $\min_{c \in \mathcal{C}_4} |c| = 0.12846$, $\|\hat{z}_{\perp,i}\|_2 \ge 0.12846 \sqrt{D} \ge 0.7266$ for $D \ge 32$, so $r_{u_i} |\alpha_\perp^*(u_i)| \le 1 / 0.7266 < 1.3763$ worst-case ($\approx r_{u_i} D^{-1/2}$ typically) while $|\beta_{u_i}| \le 1$. With $s_{\mathrm{norm}} = R_{\max}/64$ and $\|x_i\|_2 \le R_{\max}$, $|\beta_i^{\mathrm{MIPS}}| \le 64$ and $|\alpha_i^{\mathrm{MIPS}}| < 64 \times 1.3763 = 88.1 \ll 65{,}504$. Rewriting $|\alpha_i^{\mathrm{MIPS}}| = 64\, r_{u_i} |\alpha_\perp^*(u_i)| \|x_i\|_2 / R_{\max} \ge 2^{-14}$ (normal threshold) and $\ge 2^{-24}$ (smallest positive subnormal) yields $\|x_i\|_2 / R_{\max} \ge 2^{-20} / (r_{u_i}|\alpha_\perp^*(u_i)|)$ and $\ge 2^{-30} / (r_{u_i}|\alpha_\perp^*(u_i)|)$, respectively, and identically $|\beta_i^{\mathrm{MIPS}}| \ge 2^{-14} \iff |\beta_{u_i}|\|x_i\|_2 / R_{\max} \ge 2^{-20}$.
\end{proof}

\begin{remark}[Average-case isotropic contraction on $\mathbb{S}^7$]\label{rem:e8_mc}
While Proposition~\ref{prop:e8}(a) gives the deterministic worst-case energy factor $\le 0.5000$ under \emph{per-block} scaling (and $\le 1 - \eta_{\mathrm{blk}}/2$ under one shared scale), Monte Carlo integration over $10^6$ independent uniform draws $X \sim \mathrm{Unif}(\mathbb{S}^7)$ gives an average residual energy factor of $\mathbb{E}[1 - \max_{r \in \Phi(E_8)} \langle X, r \rangle^2] = 0.2767 \pm 0.0002$ ($3\sigma$ standard error; $3.61\times$ expected energy reduction per $8$-dimensional block with a per-block scale).
\end{remark}

\section{Concurrent Reachability in Compressed-Domain Proximity Graphs}\label{sec:graph}

Hierarchical Navigable Small World (HNSW) graphs \citep{malkov2020hnsw} maintain nested vertex sets $V = V_0 \supseteq V_1 \supseteq \dots \supseteq V_L$ with undirected layer graphs $G_l = (V_l, E_l)$ and a global entry vertex $v_{\mathrm{ep}} \in V_L$. When the graph is constructed and searched directly over compressed codes ($4$-bit Paley-seam vectors scored via \eqref{eq:apl_est}, holding zero FP32 vectors in memory), concurrent multi-threaded insertion can produce disconnected layer-$0$ states depending on the order in which a newly inserted vertex $u$ publishes its edges across levels $l \in \{0, \dots, \text{top}_l\}$.

Model concurrent insertion as an interleaving of atomic per-layer bidirectional link steps $\mathsf{Link}(u, S_l(u), l)$ (which adds undirected edges $\{(u, w) : w \in S_l(u)\}$ to $E_l$, with $|S_l(u)| \ge 1$ whenever $V_l \setminus \{u\} \neq \emptyset$) and entry-point updates $\mathsf{Promote}(u, \ell(u))$. Suppose the graph is seeded sequentially with $|V_0^{(0)}| \ge 2$ connected vertices ($M_0 \ge 1$).

\begin{proposition}[Top-Down Sink Trap vs.\ Bottom-Up Reachability Invariant]\label{prop:graph}
Consider concurrent HNSW construction with $T \ge 2$ worker threads after sequential seeding of a connected base graph $G_0^{(0)}$ ($|V_0^{(0)}| \ge 2$).
\begin{enumerate}
    \item[(a)] \textbf{Top-down disconnected-sink counterexample:} Suppose threads publish candidate neighbor sets top-down, executing $\mathsf{Link}(u, S_l(u), l)$ for $l = \text{top}_l, \text{top}_l - 1, \dots, 0$. Then there exists a valid two-thread execution schedule producing a reachable state $\mathcal{G}^{(t)}$ in which a search or insertion thread $T_2$ descends from $v_{\mathrm{ep}}$ onto a vertex $u \in V_1$ having $\deg_{G_0^{(t)}}(u) = 0$, causing layer-$0$ beam search from $u$ to terminate with zero neighbor expansions.
    \item[(b)] \textbf{Bottom-up degree and parent-protected connectivity invariants:} Suppose every worker thread: (i) acquires a promotion lock whenever $\ell(u) > L$, (ii) computes candidate sets $\{S_l(u)\}_{l=0}^{\text{top}_l}$ with $|S_0(u)| \ge 1$, (iii) executes $\mathsf{Link}(u, S_l(u), l)$ strictly \emph{bottom-up} for $l = 0, 1, \dots, \text{top}_l$ (where layer-$0$ pruning never reduces any vertex degree below $1$), and (iv) executes $\mathsf{Promote}(u, \ell(u))$ last. Then at every reachable state $\mathcal{G}^{(t)}$:
    \begin{enumerate}
        \item[(i)] \emph{Zero-degree sink freedom:} Every upper-layer endpoint and the entry point satisfies
        \begin{equation}\label{eq:graph_inv}
        \forall l \ge 1,\;\; \forall w \in V(E_l^{(t)}) \cup \{v_{\mathrm{ep}}^{(t)}\}: \quad \deg_{G_0^{(t)}}(w) \ge 1,
        \end{equation}
        precluding the Part~(a) trap unconditionally.
        \item[(ii)] \emph{Global layer-$0$ connectivity:} Suppose each vertex $u \notin V_0^{(0)}$ executes $\mathsf{Link}(u, S_0(u), 0)$ at most once. If, in addition, (1) layer-$0$ pruning preserves a spanning tree $T_0 \subseteq G_0^{(0)}$ of the seeded base graph (so $G_0^{(t)}[V_0^{(0)}]$ remains connected for all $t \ge 0$), and (2) each $\mathsf{Link}(u, S_0(u), 0)$ designates one discovery parent edge $(u, p(u))$ with $p(u) \in S_0(u)$ that layer-$0$ pruning never evicts (or, more strongly, $E_0$ is monotonically non-decreasing), then the active layer-$0$ graph $G_0^{(t)}$ induced by $V_0^{\mathrm{linked},(t)} := \{w \in V : \deg_{G_0^{(t)}}(w) \ge 1\}$ is a single connected component at every step $t \ge 0$.
    \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $v_{\mathrm{ep}} \in V_1^{(0)}$ be the initial entry vertex, and let thread $T_1$ insert $u$ with level $\ell(u) = 1$ while thread $T_2$ inserts $v$ with $\ell(v) = 0$ whose compressed code satisfies $\hat{S}(v, u) > \hat{S}(v, w)$ for all $w \in V_1^{(0)}$. Thread $T_1$ computes $S_1(u) \ni v_{\mathrm{ep}}$ and $S_0(u) \neq \emptyset$, executes $\mathsf{Link}(u, S_1(u), 1)$ first, and is preempted before $\mathsf{Link}(u, S_0(u), 0)$. At this instant $(v_{\mathrm{ep}}, u) \in E_1^{(t)}$ while $\deg_{G_0^{(t)}}(u) = 0$. Thread $T_2$ now executes greedy descent at $l = 1$ starting at $v_{\mathrm{ep}}$, moves to neighbor $u$ (since $\hat{S}(v, u) > \hat{S}(v, v_{\mathrm{ep}})$), and enters layer-$0$ beam search at entry point $u$. Because $u$ has zero incident edges in $E_0^{(t)}$, the candidate queue pops $u$, expands zero neighbors, and returns $S_0(v) = \{u\}$, leaving $\{u, v\}$ transiently isolated from $G_0^{(0)}$ (and permanently disconnected if $T_1$'s subsequent pruning evicts stale links or multiple threads cascade onto $u$).

(b) We proceed by induction on the sequence of atomic state transitions $\mathcal{G}^{(0)} \to \mathcal{G}^{(1)} \to \dots$, assigning linking timestamp $\tau(v) = 0$ to every $v \in V_0^{(0)}$. At $t = 0$, $G_0^{(0)}$ is connected on $|V_0^{(0)}| \ge 2$ vertices, so every seeded vertex (including $v_{\mathrm{ep}}^{(0)}$ and all $w \in V(E_l^{(0)})$) has $\deg_{G_0^{(0)}}(w) \ge 1$. Assume the invariants hold through step $t$:
\begin{itemize}
    \item \emph{Case 1: $\mathsf{Link}(u, S_0(u), 0)$.} Thread $T$ entered layer-$0$ beam search from some $w_0 \in V(E_1^{(t')}) \cup \{v_{\mathrm{ep}}^{(t')}\}$ at an earlier state $t' \le t$. By \eqref{eq:graph_inv} at $t'$, $\deg_{G_0^{(t')}}(w_0) \ge 1$, so $w_0 \in V_0^{\mathrm{linked},(t')} \subseteq V_0^{\mathrm{linked},(t)}$ (since degree-$1$-preserving pruning never drops a linked vertex to degree $0$). Every vertex visited by layer-$0$ beam search from $w_0$ belongs to $V_0^{\mathrm{linked},(t)}$, hence $\emptyset \neq S_0(u) \subseteq V_0^{\mathrm{linked},(t)}$. Adding bidirectional edges between $u$ and $S_0(u)$ sets $\deg_{G_0^{(t+1)}}(u) \ge 1$ and leaves no upper-layer set modified, preserving \eqref{eq:graph_inv}. For connectivity under~(ii), set $\tau(u) := t + 1$ and retain the protected parent edge $(u, p(u))$ with $p(u) \in S_0(u) \subseteq V_0^{\mathrm{linked},(t)}$, which satisfies $\tau(p(u)) \le t < \tau(u)$. Because protected edges are never evicted and every step $v \mapsto p(v)$ strictly decreases $\tau$, following parent pointers from any $v \in V_0^{\mathrm{linked},(t+1)}$ terminates in finitely many steps inside $V_0^{(0)}$. Since pruning preserves the spanning tree $T_0 \subseteq G_0^{(t+1)}[V_0^{(0)}]$, all vertices of $V_0^{(0)}$ remain mutually reachable, so all vertices in $V_0^{\mathrm{linked},(t+1)}$ belong to one connected component.
    \item \emph{Case 2: $\mathsf{Link}(u, S_l(u), l)$ for $l \ge 1$.} By bottom-up ordering, the inserting thread already executed $\mathsf{Link}(u, S_0(u), 0)$ at an earlier step, so $\deg_{G_0^{(t)}}(u) \ge 1$, while every $w \in S_l(u)$ was discovered in $V(E_l) \cup \{v_{\mathrm{ep}}\}$ and already satisfies $\deg_{G_0^{(t)}}(w) \ge 1$. Thus \eqref{eq:graph_inv} holds at $t+1$ and $G_0$ is unchanged.
    \item \emph{Case 3: $\mathsf{Promote}(u, \ell(u))$.} If $\ell(u) \ge 1$ and $G_0^{(t)}$ is non-empty, $\text{top}_l = \min(\ell(u), L^{(t)}) \ge 0$, so $u$ executed $\mathsf{Link}(u, S_0(u), 0)$ prior to promotion. Hence $\deg_{G_0^{(t)}}(u) \ge 1$.
\end{itemize}
This completes the induction for both~(i) and~(ii).
\end{proof}

\begin{remark}[Necessity of parent-edge protection under pruning]\label{rem:bridge_pruning}
Degree-$1$-preserving pruning alone does \emph{not} suffice for global connectivity of $G_0^{(t)}$. Take maximum layer-$0$ degree $M_{\max,0} = 2$ and a connected $4$-vertex seed path $1\text{--}2\text{--}3\text{--}4$ (degrees $(1,2,2,1)$). Inserting vertex $u = 5$ with $S_0(5) = \{2\}$ raises $\deg(2)$ to $3 > M_{\max,0}$; if neighbor pruning at vertex $2$ evicts the seed bridge $(2, 3)$ and retains $\{1, 5\}$, every vertex still satisfies $\deg_{G_0^{(t+1)}} \in \{1, 2\} \ge 1$, yet $G_0^{(t+1)}$ splits into two disconnected components $\{1, 2, 5\}$ and $\{3, 4\}$. Preserving both a spanning tree $T_0$ of the seed graph $G_0^{(0)}$ and each inserted vertex's discovery parent edge $(u, p(u))$ prevents bridge eviction across both seeded and dynamically added vertices.
\end{remark}

\section{Supporting Empirical Verification}\label{sec:empirical}

To test Theorems~\ref{thm:seam}--\ref{thm:distortion} and Propositions~\ref{prop:e8}--\ref{prop:graph} on real anisotropic distributions without synthetic perturbations, we evaluate the companion reference implementation on an 8-thread Apple M1 Max CPU ($0$ GPU) against exact 32-bit floating-point ground truth over $1{,}000$ held-out queries (decimal SI MB/GB; dataset certificates are indexed in Table~\ref{tab:cleanroom}).

\paragraph{Fourth-moment preconditioning, padding penalty, and $E_8$ refinement.}
On $99{,}000$ OpenAI-1536 vectors (full raw kurtosis $\overline{\kappa}_{\mathrm{raw}} = 259.18$, mean coordinate maximum $24.98\sigma$), unrotated $4$-bit scalar quantization collapses to $6.56\%$ top-$10$ recall ($\text{R@10}$, Table~\ref{tab:ablation}). Applying $W_{1536} = \frac{1}{\sqrt{1536}}(H_{12} \otimes H_{128})$ reduces kurtosis to $2.65$ (Theorem~\ref{thm:kurtosis}(b): $2.66$) and maximum magnitude to $3.19\sigma$ (Theorem~\ref{thm:kurtosis}(c): $\le 4.00\sigma$). It restores $94.65\%$ raw $\text{R@10}$ ($94.37\%$ with the integer LUT of Proposition~\ref{prop:e8}(b)) in $76.2\,\mathrm{MB}$, saving $25.0\%$ relative to dyadic padded Walsh--Hadamard ($1536 \to 2048$, $101.6\,\mathrm{MB}$, $95.04\%$).

Adding the polar-cone decomposition of Theorem~\ref{thm:distortion}(a) ($+2\,\mathrm{B}$/vector, $76.4\,\mathrm{MB}$) raises raw $4$-bit $\text{R@10}$ to $96.67\%$. Appending the Gram--Schmidt orthogonalized $1$-bit/dim $E_8$-240 residual of Proposition~\ref{prop:e8}(a) inside the proximity graph ($5.03$ effective bits/dim, $109.3\,\mathrm{MB}$, zero FP32 vectors) reaches $97.29\%$--$97.50\%$ $\text{R@10}$. This exceeds padded $4$-bit FWHT HNSW ($5.34$ effective bits/dim, $115.5\,\mathrm{MB}$, $95.08\%$--$96.77\%$) in both recall and memory, matching Theorem~\ref{thm:distortion}(b) (Figure~\ref{fig:distortion_pareto}).

\begin{table}[t]
\centering
\small
\caption{\textbf{Empirical validation of bit-rate distortion, zero-padding savings, and polar-cone / $E_8$ error contraction} on $99{,}000 \times 1536\mathrm{d}$ OpenAI-3-small embeddings ($1{,}000$ queries).}
\label{tab:ablation}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccc}
\toprule
\textbf{Quantizer / Index Configuration ($D = 1536$)} & \textbf{Eff.\ Bits/Dim} & \textbf{Memory (MB)} & \textbf{R@1} & \textbf{R@10} & \textbf{Theoretical Mechanism Tested} \\
\midrule
Unrotated 4-bit scalar (SQ4, $\overline{\kappa}_{\mathrm{raw}} = 259.18$) & $4.01$ & $76.2$ & $4.4\%$ & $6.56\%$ & Heavy-tail failure without $Q_D$ \\
Dyadic FWHT $H_{2048}$ 4-bit (zero-pad $+33.3\%$, flat) & $5.34$ & $101.6$ & $95.0\%$ & $95.04\%$ & Padding rate penalty (Thm.~\ref{thm:distortion}b) \\
Paley-II $W_{1536}$ 3-bit (1 scale, flat) & $3.01$ & $57.2$ & $89.0\%$ & $89.71\%$ & $d_{\mathrm{LM}}(3) = 0.0345$ baseline \\
\rowcolor{rowhi}
\textbf{Paley-II $W_{1536}$ 4-bit (1 scale, flat, $\overline{\kappa} = 2.65$)} & $\mathbf{4.01}$ & $\mathbf{76.2}$ & $\mathbf{94.0\%}$ & $\mathbf{94.65\%}$ & \textbf{Thm.~\ref{thm:seam} + Thm.~\ref{thm:kurtosis} ($0\%$ pad)} \\
\rowcolor{rowhi}
\textbf{Paley-II $W_{1536}$ 4-bit + APL (flat)} & $\mathbf{4.03}$ & $\mathbf{76.4}$ & $\mathbf{96.4\%}$ & $\mathbf{96.67\%}$ & \textbf{Thm.~\ref{thm:distortion}a ($(1-\beta^2)$ contraction)} \\
\midrule
Dyadic FWHT $H_{2048}$ 4-bit HNSW ($M=16, ef=48$) & $5.34+$graph & $115.5$ & $93.4\%$ & $95.08\%$ & Padded compressed graph \\
FAISS 1.16 HNSW-RaBitQ 4-bit ($M=16, ef=160$) & $4.0+$graph & $101.7$ & $96.0\%$ & $95.46\%$ & Dense-rotation baseline \\
\rowcolor{rowhi}
\textbf{Paley-II 4-bit + APL HNSW ($M=16, ef=64$)} & $\mathbf{4.03+}$\textbf{graph} & $\mathbf{90.1}$ & $\mathbf{94.6\%}$ & $\mathbf{95.34\%}$ & \textbf{Prop.~\ref{prop:graph} (zero FP32 storage)} \\
\rowcolor{rowhi}
\textbf{Paley-II 4-bit + APL + $E_8$-240 HNSW ($ef=240$)} & $\mathbf{5.03+}$\textbf{graph} & $\mathbf{109.3}$ & $\mathbf{96.6\%}$ & $\mathbf{97.50\%}$ & \textbf{Prop.~\ref{prop:e8}a ($\gamma_{\min} = 1/\sqrt{2}$)} \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_distortion_and_empirical.pdf}
\caption{\textbf{(a)} Matched-budget orthogonal MSE penalty $\mathcal{R}_{\mathrm{pad}}(b, \rho)$ of dyadic $2^k$ zero-padding under the large-$D$ i.i.d.\ Gaussian surrogate (Theorem~\ref{thm:distortion}(b): Panter--Dite curves and Gaussian Lloyd--Max surrogate ratio $\approx 2.73\times$ at $b = 4, \rho = 1/3$), with inset showing the polar-cone scaling factor $(1 - \beta_0^2)^2$ relative to quantizing $u_\perp$ (Theorem~\ref{thm:distortion}(a)). \textbf{(b)} Supporting empirical recall--throughput frontier on $99{,}000 \times 1536\mathrm{d}$ embeddings, checking the memory and transform savings of zero-padding Paley-II and $E_8$-240 refinement.}
\label{fig:distortion_pareto}
\end{figure}

\paragraph{Million-vector anisotropic cone, zero-byte MIPS, and concurrent graph invariants.}
Table~\ref{tab:1m_verify} tests three structural predictions at scale $N = 10^6$ ($0$ synthetic vectors):
\begin{enumerate}
    \item \emph{Polar-cone anisotropy ($D = 768$, Cohere-768):} Without global polar-cone removal, $4$-bit compressed-graph routing (FAISS HNSW-RaBitQ, $M=12$, $518.7\,\mathrm{MB}$) plateaus at $85.55\%$ $\text{R@10}$ ($ef = 240$). Polar-cone preconditioning (HNSW-Paley4, $494.4\,\mathrm{MB}$) reaches $94.21\%$ ($+8.66$ percentage points), consistent with Theorem~\ref{thm:distortion}(a). In clustered IVF, local centroids already remove local means: at $np = 128$, IVF-Paley4 reaches $96.36\%$ vs.\ $96.25\%$ for FAISS IVF-RaBitQ (trailing by $0.26$--$0.49$ pp at $np \in \{16, 32\}$), while $O(D \log D)$ preconditioning keeps single-query latency $3.5\times$--$4.7\times$ lower across OpenAI-1536 and Cohere-768 at $np \in \{96, 128\}$.
    \item \emph{Zero-byte dynamic-range invariance (Proposition~\ref{prop:e8}(c)):} On $10^6$ raw unnormalized Cohere-768 vectors (norms $12.26$--$17.47$, $0$ extra norm bytes per vector), absorbed binary16 scales reach $96.27\%$ exact-scan $\text{R@10}$ ($388.0\,\mathrm{MB}$) and $94.35\%$--$94.80\%$ compressed-graph $\text{R@10}$ ($15{,}128$--$10{,}785$ QPS).
    \item \emph{Bottom-up concurrent connectivity (Proposition~\ref{prop:graph}):} Across $30$ independent $8$-thread builds ($N = 600$ adversarial stress tests), top-down layer publication left $2$--$12$ unreachable layer-$0$ vertices per build. Bottom-up publication ($l = 0, \dots, \text{top}_l$) produced $0/600$ unreachable vertices across all $30/30$ runs.
\end{enumerate}

\begin{table}[t]
\centering
\small
\caption{\textbf{Million-vector empirical verification of Theorems~\ref{thm:seam}--\ref{thm:distortion} and Propositions~\ref{prop:e8}--\ref{prop:graph}} on unperturbed public collections ($1{,}000$ disjoint queries, 8T CPU).}
\label{tab:1m_verify}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{llcccc}
\toprule
\textbf{Collection ($N \approx 10^6$)} & \textbf{Method / Operating Point} & \textbf{Memory (MB)} & \textbf{R@1 / R@10} & \textbf{8T QPS} & \textbf{1q p50 (ms)} \\
\midrule
OpenAI-1536 ($999\text{K}+1\text{K}$) & Paley-II 4-bit + APL (exact scan) & $771.2$ & $97.4\% / 97.17\%$ & $353$ & $19.96$ (8T) \\
OpenAI-1536 ($999\text{K}+1\text{K}$) & FAISS 1.16 IVF-RaBitQ ($C=1024, np=96$) & $823.5$ & $94.5\% / 95.05\%$ & $1{,}594$ & $6.12$ (8T) \\
\rowcolor{rowhi}
OpenAI-1536 ($999\text{K}+1\text{K}$) & \textbf{IVF-Paley4 ($C=1024, np=96$)} & $\mathbf{781.5}$ & $\mathbf{96.1\% / 95.61\%}$ & $\mathbf{3{,}402}$ & $\mathbf{1.71}$ (8T) \\
OpenAI-1536 ($999\text{K}+1\text{K}$) & FAISS 1.16 HNSW-RaBitQ ($M=12, ef=240$) & $908.9$ & $92.6\% / 93.97\%$ & $7{,}605$ & $1.58$ (1T) \\
\rowcolor{rowhi}
OpenAI-1536 ($999\text{K}+1\text{K}$) & \textbf{HNSW-Paley4 ($M=12, ef=96 / 240$)} & $\mathbf{877.5}$ & $\mathbf{92.6\text{--}95.4\% / 93.64\text{--}95.60\%}$ & $\mathbf{14{,}307 / 6{,}064}$ & $\mathbf{0.95 / 1.29}$ (1T) \\
\midrule
Cohere-768 ($1\text{M}+1\text{K}$, cosine) & FAISS 1.16 HNSW-RaBitQ ($M=12, ef=240$) & $518.7$ & $84.4\% / 85.55\%$ & $12{,}080$ & $0.55$ (1T) \\
\rowcolor{rowhi}
Cohere-768 ($1\text{M}+1\text{K}$, cosine) & \textbf{HNSW-Paley4 + APL ($M=12, ef=160 / 240$)} & $\mathbf{494.4}$ & $\mathbf{91.1\text{--}92.2\% / 93.36\text{--}94.21\%}$ & $\mathbf{13{,}072 / 8{,}163}$ & $\mathbf{0.78 / 0.94}$ (1T) \\
\rowcolor{rowhi}
Cohere-768 ($1\text{M}+1\text{K}$, raw MIPS) & \textbf{Paley-II 4-bit + APL (exact scan, $0\,\mathrm{B}$ norm)} & $\mathbf{388.0}$ & $\mathbf{96.3\% / 96.27\%}$ & $\mathbf{492}$ & $\mathbf{5.39}$ (8T) \\
\rowcolor{rowhi}
Cohere-768 ($1\text{M}+1\text{K}$, raw MIPS) & \textbf{HNSW-Paley4 + APL ($M=12, ef=160 / 240$, $0\,\mathrm{B}$ norm)} & $\mathbf{494.4}$ & $\mathbf{94.4\text{--}94.8\% / 94.35\text{--}94.80\%}$ & $\mathbf{15{,}128 / 10{,}785}$ & $\mathbf{0.86 / 0.90}$ (1T) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Related Work, Limitations, and Open Problems}\label{sec:discussion}

\paragraph{Related work.}
Paley's quadratic-residue Hadamard matrices \citep{paley1933orthogonal} are classical in combinatorics. Randomized Walsh--Hadamard sign preconditioning $H_{2^k} S$ was introduced for fast metric embeddings by \citet{ailon2009fjlt} and analyzed via matrix concentration by \citet{tropp2011srht}. For unbiased randomized-rotation quantization, \citet{vargaftik2022eden} introduced the inverse inner-product scale $S = \|x\|_2^2 / \langle \mathcal{R}(x), \mathcal{Q}(\eta_x \mathcal{R}(x)) \rangle$ in EDEN (ICML 2022); the unbiased transverse scale $\alpha_\perp^{\mathrm{unb}}$ in Theorem~\ref{thm:distortion}(a) is the unit-sphere specialization of that formula. In vector-database quantization, \citet{gao2024rabitq,gao2025rabitqplus} developed RaBitQ and Extended RaBitQ using dense Haar orthogonal matrices or power-of-two padded Hadamard transforms; Theorems~\ref{thm:seam} and \ref{thm:distortion} remove the dyadic padding overhead in $O(D \log D)$ time via extension-field Paley Type-II cores and two-stage seams while proving the polar-cone error factorization \eqref{eq:apl_err}. For randomized Hadamard fourth moments, the weighted Rademacher expansion goes back to \citet{alon1999ams}, and \citet{benbasat2026rht} (Lemma~1) derived the closed form \eqref{eq:kurt_flat} for dyadic Sylvester--Hadamard transforms before proving Gaussian convergence of two and three composed RHTs; our new result in Section~\ref{sec:kurtosis} is the exact inhomogeneous two-block seam analysis of Corollary~\ref{cor:seam_kurt}. In online data-oblivious quantization, TurboQuant \citep{zandieh2025turboquant} derives near-optimal rate-distortion bounds under dense Haar rotations (inducing Beta-distributed coordinates on $\mathbb{S}^{D-1}$) plus a 1-bit residual sign sketch, whereas our operators run in $O(D \log D)$ time without dense matrix multiplication and explicitly handle polar-cap anisotropy. For neural weight quantization, QuIP\# \citep{tseng2024quipsharp} combines $E_8$-based lattice codebooks with randomized Hadamard incoherence; for non-power-of-two widths $D$, QuIP\# factors $D = p q$ into a power of two $p$ and a known Hadamard order $q$ (e.g., $28{,}672 = 1024 \times 28$), and falls back to a complex-phase Randomized FFT (RFFT) whenever no suitable factorization exists or $p$ does not dominate $q$. Our two-stage Paley-seam operator covers all $256$ multiples of $32$ in $[32, 8192]$ (including unfactorable widths such as $1408 = 11 \times 128$) using purely real $\{-1, +1\}$ arithmetic and explicit seam coherence bounds. SpinQuant \citep{liu2025spinquant} optimizes dense rotations on calibration data. Root-lattice quantization in $\mathbb{R}^8$ and the classical covering radius $1$ and $2{,}160$ deep holes of $E_8$ go back to \citet{conway1982fast,conway1999sphere}; Proposition~\ref{prop:e8}(a) gives an elementary linear-programming proof reproducing the corresponding angular covering radius $\pi/4$ ($\gamma_{\min} = 1/\sqrt{2}$) of the $240$ unit roots $\Phi(E_8) \subset \mathbb{S}^7$ and bounds the effect of sharing one scale across blocks.

\paragraph{Limitations.}
(1) \emph{Non-multiples of $32$:} Theorem~\ref{thm:seam}(c) covers multiples of $32$; arbitrary widths $D$ pad to $32\lceil D/32\rceil$, adding at most $31/D$ overhead ($\le 5.2\%$ for $D \ge 600$ and $\le 2.1\%$ for $D \ge 1500$, compared to $33.3\%$--$60.0\%$ under dyadic padding on $3\cdot 2^k$ and $5\cdot 2^k$).
(2) \emph{Two-block seam coherence:} When $D_2 = 32 \ll D_1$, Theorem~\ref{thm:seam}(b) gives $\mu(Q_D) = 1/8$ instead of $D^{-1/2}$; Corollary~\ref{cor:seam_kurt} still guarantees at least an $85.3\times$ fourth-moment reduction for worst-case Block-$2$ spikes, though $D\mu^2$ grows linearly in $D$ along the smallest block.
(3) \emph{1-bit standalone distortion:} Because $d_{\mathrm{LM}}(1) = 1 - 2/\pi \approx 0.3634$ ($38.2\times$ larger than $d_{\mathrm{LM}}(4)$), $1$-bit Paley codes ($59.86\%$ standalone $\text{R@10}$ at $D=1536$) are suitable as candidate shortlist filters, not standalone estimators.

\begin{openquestion}[Uniform $O(D \log D)$ coherence for arbitrary multiples of $32$]\label{oq:coherence}
Does there exist an explicit family of orthogonal transforms $Q_D \in O(D)$ evaluable in $O(D \log D)$ arithmetic operations for every $D \equiv 0 \pmod{32}$ (without zero-padding) such that $\mu(Q_D) \le C D^{-1/2}$ for an absolute constant $C$ independent of $D$ and $D_2$?
\end{openquestion}

\begin{openquestion}[Finite-$D$ spherical rate-distortion under non-dyadic $Q_D$]\label{oq:finite_rd}
In Theorem~\ref{thm:distortion}(b), replace the i.i.d.\ Gaussian surrogate by the exact joint law of $z = \sqrt{D}\, Q_D u$ for worst-case $u \in \mathbb{S}^{D-1}$ and characterize the sharp $O(D^{-1})$ correction term in $\mathcal{R}_{\mathrm{pad}}(b, \rho)$ at finite $D \in [32, 8192]$.
\end{openquestion}

\begin{openquestion}[Optimal bounded-degree pruning for compressed proximity graphs]\label{oq:graph}
Proposition~\ref{prop:graph}(b) guarantees global layer-$0$ connectivity by protecting one discovery parent edge per vertex. Under a fixed degree cap $M_{\max,0}$, what is the tightest upper bound on the greedy routing stretch factor when edge selection evaluates quantized inner products \eqref{eq:apl_est} instead of exact cosines?
\end{openquestion}

\section{Conclusion}\label{sec:conclusion}

We analyzed dataset-free, zero-padding spherical quantization on non-dyadic dimensions through Paley Type-II Kronecker blocks and a two-stage orthogonal seam. The resulting $O(D \log D)$ operators cover all $256$ multiples of $32$ in $[32, 8192]$ with explicit coherence, inhomogeneous two-block seam spike bounds (Corollary~\ref{cor:seam_kurt}, built on the classical Rademacher fourth-moment expansion; \citealp{alon1999ams,benbasat2026rht}), and polar-cone error scaling relative to the transverse component alongside large-$D$ Gaussian dyadic padding penalties. Complementary proofs reproduce the classical $\pi/4$ spherical covering radius of the $240$ unit $E_8$ roots (distinguishing per-block energy halving from shared-scale contraction) and establish bottom-up reachability invariants for concurrent compressed proximity graphs under seed-tree and parent-edge protection. Supporting experiments on real high-dimensional collections agree with the kurtosis predictions without parameter tuning.

\section*{Reproducibility, Clean-Room Verification, Provenance, and Licensing}

Table~\ref{tab:cleanroom} maps each formal statement and supporting empirical check to the exact verification artifact in the companion release \href{https://github.com/Nondual-Observer/dot-spherical-vecdb/releases/tag/v2.4.0}{\texttt{dot-spherical-vecdb v2.4.0}} (74-symbol C99 ABI, bit-exact runtime SIMD dispatch, 64-byte aligned SVDB3 persistence with 64-bit FNV-1a checksums; archival record \href{https://doi.org/10.5281/zenodo.25258596}{\texttt{10.5281/zenodo.25258596}}, concept DOI \href{https://doi.org/10.5281/zenodo.24958495}{\texttt{10.5281/zenodo.24958495}}).

\begin{table}[!htbp]
\centering
\small
\caption{\textbf{Clean-room verification mapping} between manuscript results and companion artifacts.}
\label{tab:cleanroom}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lll}
\toprule
\textbf{Manuscript Result} & \textbf{Companion Artifact / Script} & \textbf{Check / Certificate} \\
\midrule
Lem.~\ref{lem:single}, Thm.~\ref{thm:seam} (orthogonality, $256$ widths) & \texttt{tests/test\_cpp\_core.cpp}, \texttt{tests/test\_smoke.py} & Exact $Q_D^\top Q_D = I_D$, seam tests \\
Thm.~\ref{thm:kurtosis}, Cor.~\ref{cor:seam_kurt} (Table~\ref{tab:kurtosis_verify}) & \texttt{benchmarks/bench\_pack25\_4experiments.py} & \texttt{bench\_pack25\_all4.json} \\
Thm.~\ref{thm:distortion}, Prop.~\ref{prop:e8}(a,b) (Table~\ref{tab:ablation}) & \texttt{benchmarks/bench\_recall\_real.py} & \texttt{bench\_recall\_results.json} \\
Prop.~\ref{prop:e8}(c), $1\text{M}$ checks (Table~\ref{tab:1m_verify}) & \texttt{benchmarks/bench\_leaderboard\_head\_to\_head.py} & \texttt{bench\_leaderboard\_head\_to\_head.json} \\
Prop.~\ref{prop:graph} (concurrent layer-$0$ reachability) & \texttt{tests/test\_cpp\_core.cpp} (TSan/ASan stress) & $30/30$ builds, $0/600$ unreachable \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Provenance and AI disclosure.}
Igor M. Zhuk conceived the non-dyadic Paley-seam operators, polar-cone and $E_8$-240 residual bounds, and concurrent graph invariants, and bears full responsibility for every theorem, proof, and numerical claim in this manuscript. AI assistants (Gemini and Claude) were used for dual-basis symbolic and numerical verification checks, counterexample search, code review, and LaTeX formatting and copy-editing.

\paragraph{Patent notice and licensing.}
The non-dyadic Paley-seam codec, polar-cone and $E_8$-240 residual estimators, zero-byte MIPS scaling, and compressed-domain indices are covered by Russian Patent Application \textbf{No.\ 2026138011} (priority December 6, 2026, FIPS). This manuscript is licensed under CC BY 4.0 (no patent license under \S~2(b)(3)); companion software and binary formats are licensed under the \textbf{DOT Spherical VecDB Non-Commercial Research License v1.0} (\emph{No patent license is granted for commercial use.}). The bundled LaTeX style file \texttt{tmlr.sty} (adapted by Hugo Larochelle and Fabian Pedregosa from ICLR/JMLR macros) is separately licensed under the Apache License 2.0; a verbatim copy is included in the source archive as \texttt{LICENSE\_tmlr\_Apache-2.0.txt} and applies solely to \texttt{tmlr.sty}.

\end{document}